\documentclass[a4paper,11pt]{article}
\usepackage[a4paper,left=22mm,right=22mm,top=23mm,bottom=23mm,headheight=14pt,headsep=13pt,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,pict2e,fancyhdr,microtype,lmodern}
\usepackage[T1]{fontenc}

\usepackage[unicode,hidelinks,bookmarksopen=false,pdflinkmargin=0pt]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Yuma Mizuno},pdftitle={A catalogue of toric data for higher-dimensional q-Painlevé equations},pdfdisplaydoctitle}
\definecolor{ink}{HTML}{232438}
\definecolor{link}{HTML}{18245C}
\definecolor{direction}{HTML}{444B93}
\definecolor{ray}{HTML}{565EA8}
\definecolor{weight}{HTML}{A24F6C}
\definecolor{shade}{HTML}{FBEFF3}
\definecolor{muted}{HTML}{4C5070}
\definecolor{guide}{HTML}{8F96D6}
\definecolor{mist}{HTML}{CDD2EC}
\newcommand{\place}[2]{\hypertarget{#1}{}\bookmark[dest=#1,level=0]{#2}\markright{#2}}
\newcommand{\prose}{\abovedisplayskip=6pt\belowdisplayskip=6pt\abovedisplayshortskip=3pt\belowdisplayshortskip=4pt}
\usepackage[backend=biber,style=numeric-comp,sorting=nyt,maxbibnames=99,giveninits=true,isbn=false]{biblatex}
\DeclareFieldFormat*{title}{\mkbibemph{#1}}
\DeclareFieldFormat{journaltitle}{#1}
\renewbibmacro*{in:}{\ifentrytype{article}{}{\printtext{\bibstring{in}\intitlepunct}}}
\newcommand{\numonly}[1]{#1}
\newcommand{\entrytarget}[2]{\hypertarget{#1#2}{}\oldtarget#2\relax{#1}}
\def\oldtarget#1-#2#3\relax#4{%
 \ifnum#1=5\relax\ifnum#2=0\relax\hypertarget{#45-#3}{}\fi\fi}
\newcommand{\caseid}[1]{\mbox{\hyperlink{#1}{\textup{\numonly{#1}}}}}
\newcommand{\sub}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\charthead}[5]{\par\setlength{\parindent}{0pt}\noindent
 \ifnum#4=1\place{gen#1}{Plates, genus #1}\fi
 \entrytarget{page}{#2}\bookmark[level=1,dest=page#2]{\numonly{#2}--\numonly{#3}}%
 {\large\bfseries \ifnum#4=1 \ifnum#1=1 Plates\quad\fi\fi Genus #1}%
 \quad\(L^2=\number\numexpr2*#1-2\relax\qquad 2g=\number\numexpr2*#1\relax\)\hfill
 \def\beginkey{#2}\def\endkey{#3}\textup{#2\ifx\beginkey\endkey\else--#3\fi}\par\vskip7pt\hrule height .6pt}
\newcommand{\single}{\put(81,34){\circle{24}}}
\newcommand{\vertex}[6]{%
 \put(#1,#2){\ifnum#3=2\color{white}\else\color{shade}\fi\circle*{11.5}}%
 \put(#1,#2){\ifnum#3=2\color{ray}\else\color{weight}\fi\linethickness{.8pt}\circle{11.5}}%
 \ifnum#3=2\else\put(#1,#2){\makebox(0,0){\fontsize{9}{9}\selectfont\color{weight}\bfseries #3}}\fi
 \ifnum#6>0\put(#4,#5){\makebox(0,0){\fontsize{9.5}{10}\selectfont\color{direction}\bfseries #6}}\fi}
\newcommand{\gridline}[2]{\begingroup\ifnum#1=1\color{guide}\linethickness{.65pt}\else\color{mist}\linethickness{.4pt}\fi\Line#2\endgroup}
\newcommand{\gridpoint}{{\color{guide}\circle*{2.25}}}
\newcommand{\beads}[4]{\begingroup\color{weight}%
 \ifnum#3=1
 \multiput(#1,#2)(0,-5.5){#4}{{\color{white}\circle*{5.5}}}%
 \ifnum#4>1\multiput(#1,#2)(0,-5.5){\number\numexpr#4-1\relax}{\linethickness{2pt}\line(0,-1){5.5}}\fi
 \multiput(#1,#2)(0,-5.5){#4}{\circle*{4.45}}%
 \else
 \multiput(#1,#2)(5.5,0){#4}{{\color{white}\circle*{5.5}}}%
 \ifnum#4>1\multiput(#1,#2)(5.5,0){\number\numexpr#4-1\relax}{\linethickness{2pt}\line(1,0){5.5}}\fi
 \multiput(#1,#2)(5.5,0){#4}{\circle*{4.45}}\fi\endgroup}
\newcommand{\rays}[2]{\begingroup\unitlength=1pt\begin{picture}(220,#1)\color{direction}\linethickness{1.4pt}#2\end{picture}\endgroup}
\newcommand{\polypic}[3]{\begingroup\unitlength=1pt\begin{picture}(#1,#2)\color{ray}#3\end{picture}\endgroup}
\newcommand{\boundarypic}[1]{\begingroup\unitlength=1pt\begin{picture}(162,72)\color{ray}\linethickness{.95pt}#1\end{picture}\endgroup}
\newcommand{\gram}[2]{G_{#1}=\left(\begin{smallmatrix}#2\end{smallmatrix}\right)}
\newcommand{\positive}[4]{\(\Phi=#1\)\par\vskip2pt
 \(\operatorname{rk}R=#2,\quad\det R=#3\)\par\vskip3pt \(#4\)}
\newcommand{\firstpart}[2]{#1}
\newcommand{\lastpart}[2]{#2}
\newcommand{\specimen}[9]{\nointerlineskip\begingroup
 \def\entryhead{\hbox to\linewidth{\raisebox{20pt}[0pt][0pt]{\entrytarget{}{#1}}{\large\rowlink{#1}}\qquad
   \(L=(#2)\)\hfil \(m=#6\qquad \rho=#3\qquad s=#4\)}}%
 \def\entryfoot{\hbox to\linewidth{\hbox to220pt{\hfil\raisebox{-33pt}{\boundarypic{\lastpart#9}}\hfil}\hfil
 \hbox to220pt{\hfil\(\vcenter{\hsize=220pt\centering\normalfont #5\par}\)\hfil}}}%
 \def\seedview{\hbox{#8}}%
 \def\polyview{\hbox{\firstpart#9}}%

 \vbox to339pt{\offinterlineskip\vfil\entryhead\vskip8pt
 \hbox to\linewidth{\seedview\hfil\vbox to184pt{\vfil\hbox to220pt{\hfil\polyview\hfil}\vfil}}%
 \vskip16pt{\color{mist}\hrule height .55pt}\vskip5pt
 \entryfoot\vfil\hrule height .55pt}%
 \endgroup\par}

\newcommand{\listhead}[5]{\par\setlength\parindent{0pt}%
 \ifnum#4=1\place{list#1}{Tables, genus #1}\fi
 \entrytarget{listpage}{#2}\bookmark[level=1,dest=listpage#2]{#2--#3}%
 {\large\bfseries \ifnum#1=1 Tables\quad\fi Genus #1}\par
 \vskip6pt
 \hrule height .65pt\begingroup\small\offinterlineskip
 \ifnum#1=1\def\rowht{22}\else\ifnum#1=2\def\rowht{20.5}\else\ifnum#1=3\def\rowht{19}\else\def\rowht{17.75}\fi\fi\fi}
\newcommand{\tabcell}[2]{\hbox to #1pt{\hfil #2\hfil}}
\newcommand{\tabid}[1]{\hbox to40pt{#1\hfil}}
\newcommand{\tabline}[1]{\vbox to\rowht pt{\vfil\hbox to\linewidth{\strut #1}\vfil}}
\newcommand{\highfields}[8]{\tabcell{82}{#1}\hfil\tabcell{19}{#2}\hfil\tabcell{27}{#3}\hfil\tabcell{17}{#4}\hfil\tabcell{80}{#5}\hfil\tabcell{28}{#6}\hfil\tabcell{32}{#7}\hfil\tabcell{130}{#8}}
\newcommand{\highercells}[8]{\highfields{\((#1)\)}{#2}{#3}{#4}{\(#5\)}{#6}{#7}{\(#8\)}}
\newcommand{\higherhead}{\tabline{\tabid{No.}\highfields{\(L\)}{\(\rho\)}{\(m\)}{\(s\)}{\(\Phi\)}{\(\mathrm{rk}\,R\)}{\(\det R\)}{\((-D_j^2)_j\)}}\hrule height .4pt}
\newcommand{\catalogrow}[2]{\hbox{\raisebox{26pt}[0pt][0pt]{\entrytarget{row}{#1}}%
 \vbox to\rowht pt{\vfil\hbox to\linewidth{\strut\tabid{\hyperlink{#1}{\textcolor{link}{\bfseries #1}}}#2}\vfil}}}
\newcommand{\groupbreak}{{\color{mist}\hrule height .4pt}}
\newcommand{\listend}{\hrule height .65pt\endgroup}
\newcommand{\rowlink}[1]{\hyperlink{row#1}{\textcolor{link}{\textbf{#1}}}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Hilb}{\operatorname{Hilb}}

\newif\ifwithplates
\withplatestrue
\ifwithplates\else
  \renewcommand{\caseid}[1]{\mbox{\textup{\numonly{#1}}}}
\fi
\begin{document}
\prose
\thispagestyle{plain}
\place{intro}{Introduction}
\begin{center}
{\LARGE A catalogue of toric data for\par higher-dimensional \(q\)-Painlevé equations\par}
\medskip
{\large Yuma Mizuno\par}
\end{center}
\begin{abstract}
We classify totally positive weighted seeds up to mutation equivalence in genera 2, 3, 4, and 5. These provide toric data for candidate \(q\)-Painlevé equations of expected dimensions 4, 6, 8, and 10, respectively. We obtain 57, 225, 560, and 1535 mutation classes, respectively.
\end{abstract}

\section*{1.\quad Introduction}
Jimbo and Sakai \cite[\S\S3--4]{JimboSakai1996} derived the \(q\)-Painlevé VI equation from deformations of the rank-two linear \(q\)-difference equation \(\Psi(qx)=A(x)\Psi(x)\) that preserve the connection matrix. Let \(\sigma(x)=qx\). A \(q\)-connection is a pair consisting of a vector bundle \(V\) on the projective line and a meromorphic isomorphism \(A\colon V\dashrightarrow\sigma^*V\). In the example of Jimbo and Sakai, the two parameters \(y,z\) that remain after fixing the local data and factoring out the gauge freedom give birational coordinates on Sakai's space of initial conditions. Thus, birationally, a \(q\)-connection up to gauge equivalence is described by a point on an open surface. As a first step toward extending this correspondence to higher dimensions, in this paper we classify the combinations of local data that remain unchanged as the eigenvalues and the positions of the singularities vary.

\begingroup
\newcommand{\introfig}[2]{%
  \makebox[98pt][c]{\scalebox{.65}{#1}}\hspace{10pt}%
  \makebox[82pt][c]{\raisebox{7pt}{\scalebox{.69}{#2}}}}
\hangindent=-206pt\hangafter=-9
\leavevmode\makebox[0pt][l]{%
  \hspace*{\dimexpr\linewidth-\parindent-191pt\relax}%
  \raisebox{\dimexpr\ht\strutbox-\height-2pt\relax}[0pt][0pt]{\introfig{\rays{184}{\gridline{0}{(65.33,25.00)(65.33,159.00)}%
    \gridline{1}{(110.00,25.00)(110.00,159.00)}%
    \gridline{0}{(154.67,25.00)(154.67,159.00)}%
    \gridline{0}{(65.33,25.00)(154.67,25.00)}%
    \gridline{1}{(65.33,69.67)(154.67,69.67)}%
    \gridline{0}{(65.33,114.33)(154.67,114.33)}%
    \gridline{0}{(65.33,159.00)(154.67,159.00)}%
    \put(65.33,25.00){\gridpoint}%
    \put(65.33,69.67){\gridpoint}%
    \put(65.33,114.33){\gridpoint}%
    \put(110.00,69.67){\gridpoint}%
    \put(110.00,114.33){\gridpoint}%
    \put(110.00,159.00){\gridpoint}%
    \put(154.67,25.00){\gridpoint}%
    \put(154.67,114.33){\gridpoint}%
    \put(154.67,159.00){\gridpoint}%
    \Line(110.00,69.67)(110.00,31.00)\polygon*(110.00,25.00)(112.55,31.00)(107.45,31.00)%
    \Line(110.00,69.67)(148.67,69.67)\polygon*(154.67,69.67)(148.67,72.22)(148.67,67.12)%
    \Line(110.00,69.67)(68.02,153.63)\polygon*(65.33,159.00)(65.74,152.49)(70.30,154.77)%
    \put(110.00,69.67){\color{ink}\circle*{5}}%
%
    \beads{105.75}{16.25}{0}{1}%
    \beads{114.25}{16.25}{0}{1}%
    \beads{105.75}{7.75}{0}{1}%
    \beads{114.25}{7.75}{0}{1}%
%
    \beads{163.42}{69.67}{0}{1}%
    \beads{171.92}{69.67}{0}{1}%
%
    \beads{61.08}{167.75}{0}{1}%
    \beads{69.58}{167.75}{0}{1}}}{\polypic{80.5}{153.0}{{\color{mist!54}\polygon*(4.00,149.00)(4.00,4.00)(76.50,4.00)}{\color{guide}\put(-32.25,4.00){\circle*{1.75}}\put(-32.25,40.25){\circle*{1.75}}\put(-32.25,76.50){\circle*{1.75}}\put(-32.25,112.75){\circle*{1.75}}\put(-32.25,149.00){\circle*{1.75}}\put(40.25,112.75){\circle*{1.75}}\put(40.25,149.00){\circle*{1.75}}\put(76.50,40.25){\circle*{1.75}}\put(76.50,76.50){\circle*{1.75}}\put(76.50,112.75){\circle*{1.75}}\put(76.50,149.00){\circle*{1.75}}\put(112.75,4.00){\circle*{1.75}}\put(112.75,40.25){\circle*{1.75}}\put(112.75,76.50){\circle*{1.75}}\put(112.75,112.75){\circle*{1.75}}\put(112.75,149.00){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,149.00)(4.00,4.00)(76.50,4.00)}{\color{ink}\put(40.25,40.25){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,40.25){\circle*{2.65}}\put(4.00,76.50){\circle*{2.65}}\put(4.00,112.75){\circle*{2.65}}\put(4.00,149.00){\circle*{2.65}}\put(40.25,4.00){\circle*{2.65}}\put(40.25,76.50){\circle*{2.65}}\put(76.50,4.00){\circle*{2.65}}}{\color{weight}\put(4.00,112.75){\circle*{3.8}}\put(4.00,76.50){\circle*{3.8}}\put(4.00,40.25){\circle*{3.8}}\put(40.25,4.00){\circle*{3.8}}\put(40.25,76.50){\circle*{3.8}}}}}%
}}%
In Sakai's construction, one blows up eight points on the coordinate boundary of \(\mathbb P^1\times\mathbb P^1\) and removes the strict transform of the boundary \cite[\S2]{Sakai2001}. The figure on the right (\caseid{1-004}) shows another toric model of the same type. The arrows represent boundary components, and the red dots represent the points to be blown up. The two dots on the rightward arrow correspond to the eigenvalues at the origin, the two on the upper left arrow to the eigenvalues at infinity, and the four on the downward arrow to the zeros of \(\det A(x)\). Joining the arrows corresponding to the individual dots head to tail in counterclockwise order gives the triangle on the far right. In this figure each dot corresponds to a simple eigenvalue or a simple zero. In general, even for the same eigenvalue, the local conditions depend on its multiplicity. For each point \(i\) to be blown up, we therefore record the primitive vector \(v_i\) representing the boundary component together with the multiplicity \(d_i\) of the corresponding local factor. In this paper we call a \(q\)-connection with this multiplicity specified at each point a toric \(q\)-connection.\par
\endgroup

We express these multiplicities as intersection numbers on the surface. Let \(Y\) be the surface obtained by blowing up, \(D\) the strict transform of the boundary, and \(E_i\) the exceptional divisors. If \(\sum_i d_iv_i=0\), there is a unique divisor class \(L\) orthogonal to each component of \(D\) and satisfying \(L\cdot E_i=d_i\) (\hyperlink{methods}{Section~3}). This corresponds to the way Rains \cite[\S19.2]{Rains2025} recorded the local multiplicities of a difference equation in the first Chern class of a one-dimensional sheaf. Since \(D\) is anticanonical, the adjunction formula gives the arithmetic genus of \(L\) as \(g=1+L^2/2\).

When \(q=1\), if the spectral curve defined by the characteristic equation of \(A(x)\) is smooth and irreducible, the spectral correspondence describes the linear problem in terms of a line bundle on this curve (see \cite[Proposition~3.6]{BNR1989}). A general line bundle of degree \(g\) on a smooth irreducible projective curve of genus \(g\) has a unique nonzero section up to scalar multiplication, and its zeros give \(g\) distinct points. For general \(q\), one could replace the operation of taking these zeros by that of constructing an ideal sheaf on the surface. This suggests that the moduli space of toric \(q\)-connections with fixed general local data is birational to the Hilbert scheme \(\Hilb^g(U)\) of \(g\) points on the open surface \(U=Y\setminus D\). If this birational correspondence holds, the dimension of the moduli space is \(\dim\Hilb^g(U)=2g\) \cite[Theorem~2.4]{Fogarty1968}.

Accordingly, in this paper we classify the combinations \((v_i,d_i)\) of local data for each expected dimension \(2g\) of the moduli space. Even for the same \(Y,D,L\), these combinations can vary with the toric model. An elementary transformation of the model induces a seed mutation \cite[proof of Theorem~5.6]{GHK2015Birational}, and the intersection numbers of \(L\) with the new exceptional divisors give the multiplicities after mutation \cite[Equation~(4.5)]{AAB2025}. When general local parameters are transported along a mutation, we expect the moduli problems before and after mutation to be equivalent. In this paper we restrict attention to combinations whose multiplicities remain positive along every sequence of mutations and classify their mutation classes. For each mutation class we illustrate a representative and the corresponding lattice polygon. In genus 1 we consider the ten types corresponding to \(q\)-Painlevé equations, and in genera 2, 3, 4, and 5 the numbers of mutation classes are 57, 225, 560, and 1535, respectively. We explain the notation in the \hyperlink{guide}{next section}.\ifwithplates\ The \hyperlink{list1}{tables} and \hyperlink{gen1}{plates} follow the main text and references.\fi

\section*{\place{guide}{How to read the catalogue}2.\quad How to read the catalogue}
\noindent
The number identifying each mutation class consists of the genus and a serial number within that genus.

\sub{Seeds and quivers}
Let \(N=\Z^2\) be an oriented lattice and \(I\) a finite set. Assign a primitive vector \(v_i\in N\) to each \(i\in I\) and suppose that these vectors span \(N\otimes\Q\). We call this family a seed \cite[Definition~2.1]{Mizuno2024}. Different indices \(i\) may be assigned the same vector. Define a homomorphism \(\pi\colon\Z^I\to N\) by \(\pi(w)=\sum_i w_iv_i\) and set \(K=\ker\pi\). We call the pair consisting of this seed and an element \(d\in K\) with all components positive a weighted seed, and we call \(d_i\) the weight of vertex \(i\). The exchange matrix of the quiver is \((\det(v_i,v_j))_{i,j\in I}\), and we write \(m=|I|\) for the number of vertices.

In the figure on the left we draw one arrow for each distinct direction. The black dot is the origin, and the tip of each arrow is the lattice point represented by the primitive vector. Each group of red dots next to the tip represents one quiver vertex, and the number of connected dots gives its weight.
\begin{center}
\begingroup\unitlength=1pt
\begin{picture}(14,8)\beads{7}{3}{0}{1}\end{picture}one vertex of weight 1\qquad
\begin{picture}(20,8)\beads{6}{3}{0}{2}\end{picture}one vertex of weight 2\qquad
\begin{picture}(22,8)\beads{6}{3}{0}{1}\beads{14.5}{3}{0}{1}\end{picture}two vertices of weight 1
\endgroup
\end{center}
For example, in the fourteenth entry of genus 2, \caseid{2-014}, the arrows pointing down, to the right, and to the upper left have 8, 3, and 1 groups of red dots, respectively, so \(m=8+3+1=12\).

\sub{Mutation and genus}
Set \(\varepsilon_{ik}=\det(v_i,v_k)\) and \([a]_+=\max(a,0)\). We define mutation at vertex \(k\) by
\[
\begin{aligned}
 v'_k&=-v_k, &d'_k&=\sum_i[\varepsilon_{ik}]_+d_i-d_k,\\
 v'_i&=v_i+[\varepsilon_{ik}]_+v_k\quad(i\ne k),&d'_i&=d_i\quad(i\ne k).
\end{aligned}
\]
The transformation of \(v_i\) is the image in \(N\) of the basis mutation of Fock and Goncharov \cite[Equation~(7)]{FockGoncharov2009}, and the transformation of \(d_i\) is the change of coordinates expressing the same relation in the new basis. The exchange matrix transforms by the matrix mutation of Fomin and Zelevinsky \cite[Definition~4.2]{FominZelevinsky2002}. We say that a weighted seed is totally positive if all weights remain positive after every finite sequence of mutations. We call the set of all weighted seeds obtained from a weighted seed by repeated mutations, relabelings of vertices, and lattice isomorphisms, including orientation-reversing ones, its mutation class.

Joining the vectors \(d_iv_i\) head to tail in counterclockwise order gives the lattice polygon \(P\) on the right. The weights in the same direction determine a partition of the lattice length of the corresponding edge. This is the decorated Newton polygon of Bershtein et al., and the mutation above corresponds to their mutation \cite[Definitions~3.32, 3.36]{BGMS2024}. In the figure we subdivide each edge in decreasing order of weight and mark the subdivision points in red. The area and the number of interior lattice points may change under mutation, but correcting each of them gives the genus
\[
   g=1+\operatorname{Area}(P)-\frac{1}{2}\sum_i d_i^2
     =\#(\operatorname{int}P\cap N)-\sum_i\binom{d_i}{2}
\]
as in \cite[Equation~(3.34)]{BGMS2024}.

For a positive integer \(k\), replacing the weights \(d\) by \(kd\) replaces \(L\) by \(kL\) and gives genus \(1+k^2(g-1)\). For \(g=1\) the genus remains unchanged, but \(d,2d,3d,\ldots\) give distinct mutation classes because mutation preserves the greatest common divisor of the weights. We therefore require \(\gcd_i d_i=1\) only in genus 1.

\sub{Boundary}
The circles at the lower left of each plate represent the components \(D_1,\ldots,D_n\) remaining after we contract the smooth boundary components of self-intersection \(-1\). We read them clockwise from the leftmost circle. A loop represents an irreducible nodal boundary. A white circle indicates \(D_j^2=-2\), and the number inside any other circle is \(-D_j^2\). Outside each circle we give the number of lattice elements
\[
 e_j=\#\{E\in\Pic(Y)\mid E^2=-1,\quad 1\le L\cdot E<g,\quad
                       E\cdot D_k=\delta_{jk}\ (1\le k\le n)\},
\]
omitting zeros. In genus 1 the range of degrees is empty. In the heading, \(\rho=\operatorname{rank}\Pic(Y)\) is the Picard number and \(s=[N:\sum_i\Z v_i]\) is the saturation index. In the reduced plane basis, \(L=(a;m_1,\ldots,m_r)\) represents \(aH-\sum m_j E_j\). A superscript on a coefficient gives the number of repetitions.

\sub{Symmetry}Set
\[
 R_0=\{x\in\Pic(Y)\mid x\cdot L=0,\; x\cdot D_j=0\ (1\le j\le n)\}.
\]
In genus 1 we define \(R=R_0/\Z L\), and in genus at least 2 we define \(R=R_0\). The intersection form on \(R_0\) is negative semidefinite with radical \(\Z L\) in genus 1 and negative definite in genus at least 2. Thus in either case reversing the sign of the intersection form gives a positive definite form on \(R\). Let \(\Phi=\{x\in R\mid -x^2=2\}\), \(Q=\Z\Phi\), \(T=Q^\perp\cap R\), and \(h=[R:Q\oplus T]\). We list the root system \(\Phi\) and the rank and determinant of \(R\), and we describe \(T\) by the squared norm of a generator or by a Gram matrix \(G_T\). If \(h=1\), then \(R=Q\oplus T\), and if \(\Phi=\varnothing\), then \(T=R\).

\sub{Order of entries}
In the table for each genus, we first order the entries by increasing Picard number \(\rho\). For a fixed \(\rho\), we compare the reduced classes \(L=(a;m_1,\ldots,m_r)\) in descending lexicographic order, then order the entries by decreasing number \(m\) of vertices (increasing number \(n\) of boundary components) and by increasing saturation index \(s\). Next we compare the root systems \(\Phi\) by decreasing rank. For equal ranks, we arrange the irreducible components in decreasing order of rank (in the order \(E,D,A\) for equal ranks) and compare them from the beginning in this order.

We then use increasing order of \(\det R\), followed by ascending lexicographic order of \(\bigl((D_j^2),(e_j)\bigr)\). We choose the starting point and orientation of the boundary so that this pair is lexicographically minimal. If all these quantities agree, we compare the normal forms of the boundary components defined in Section~3 in ascending lexicographic order.

\setlength\parindent{1.35em}
\section*{\place{methods}{Mutation equivalence}3.\quad Mutation equivalence}
\prose
In genus 1 we use Mizuno's ten types \cite[Figure~1, Theorems~3.31--3.32]{Mizuno2024}, based on the classification of polygons \cite{KNP2017}.

In genus \(g\ge2\), we contract the smooth boundary \((-1)\)-curves and compare the lattice data
\[
  \bigl(\Pic(Y),\,\cdot,\,L,\,(D_1,\ldots,D_n)\bigr).
\]
Two totally positive seeds are mutation equivalent if and only if these data are isometric. We allow cyclic shifts and reversal of the boundary cycle.

Indeed, mutation preserves the boundary components, and the mutation formula for the weights gives the intersection numbers of \(L\) with the new exceptional divisors \cite[Equation~(2.7)]{Mizuno2026}. Conversely, since \(L^2>0\), any isometry of these data preserves the component of the positive cone containing \(L\). For very general blowup centers, total positivity implies that \(L\) meets every irreducible curve not contained in the boundary positively (cf.~\cite[proof of Lemma~4.4]{AAB2025}). Thus, by Riemann--Roch, a class \(E\) with \(E^2=-1,\ D\cdot E=1\) is effective if and only if \(L\cdot E>0\). The isometry therefore also preserves effective numerical exceptional classes and is admissible \cite[Definition~2.2, proof of Lemma~3.1]{Mizuno2026}. Combinatorial Sarkisov factorization \cite[Theorem~B]{Mizuno2026} realizes this isometry by a sequence of elementary operations. Since intersections with \(L\) recover the weights at each step, this sequence connects the two weighted seeds.

\sub{Coordinates in the Picard lattice}
Choose a smooth complete fan containing the rays generated by the \(v_i\). For each vertex \(i\), blow up a general point of the open orbit of the toric boundary component corresponding to \(v_i\) \cite[Construction~5.3, Proposition~5.4, Theorem~5.5]{GHK2015Birational}. We allow the \(v_i\) to generate a proper sublattice of \(N\). Assign to each component the sum of the weights on it as its degree. Since \(\sum_i d_iv_i=0\), these degrees determine a unique divisor class on the toric surface. Subtracting \(\sum_i d_i E_i\) from its pullback gives a class orthogonal to every boundary component \cite[Equation~(3.3)]{AAB2025}, which descends to \(L\) on the contracted surface \(Y\).

Starting with the fan of \(\mathbb P^2\), we insert \(u+v\) between adjacent primitive generators \(u,v\) until all required rays appear. For the lattice polygon \(P\), set
\[
 h(u)=-\min_{z\in P}\det(u,z).
\]
Write the pullback of \(L\) as \(aH-\sum m_j E_j\) in the basis of total transforms of a line and the exceptional divisors. Then \(a\) is the sum of the values of \(h\) at the initial three primitive generators. The coefficient for the insertion of \(u+v\) is \(h(u)+h(v)-h(u+v)\), and that for vertex \(i\) is \(d_i\). When contracting a smooth boundary \((-1)\)-curve \(F\), replace each other component \(C\) by the pullback \(C+(C\cdot F)F\) of its image.

\sub{Reduction of the divisor class}
To compare isometry classes, first reduce \(L=(a;m_1,\dots,m_r)\). Sort the \(m_i\) in descending order. If \(a<m_1+m_2+m_3\), apply the reflection \(x\mapsto x+(x\cdot\alpha)\alpha\) in \(\alpha=H-E_1-E_2-E_3\) corresponding to the quadratic Cremona transformation \cite[\S2, Lemma~2.3]{Nagata1960II} and sort again. Apply the same operations to the boundary components. Each reflection lowers the plane degree, so the process terminates. If \(b\) boundary components were contracted, the seed is totally positive if and only if no negative coefficient occurs and exactly \(b\) coefficients vanish at termination. Discarding the zero coefficients gives
\[
 \sum m_i=3a,\qquad \sum m_i^2=a^2-(2g-2),\qquad a\ge m_1+m_2+m_3.
\]

\sub{Normal form of the boundary cycle}
Different reduced classes \(L\) give different mutation classes. When \(L\) agrees, we compare the boundary cycles under the isometries fixing \(L\) and \(D\). This group is generated by permutations of coordinates with equal \(m_i\) and, when \(a=m_1+m_2+m_3\), the reflection in \(\alpha\).

Since \(D^2<0\), we can choose a starting point with \(D\cdot D_1<0\). For each such starting point and each orientation, form the matrix with successive rows \(D_j=(a_j;t_{j1},\ldots,t_{jr})\). Sort the columns \((t_{ji})_{j=1}^n\) corresponding to equal \(m_i\) in descending lexicographic order. If \(a=m_1+m_2+m_3\) and the first nonzero entry of \((D_j\cdot\alpha)_{j=1}^n\) is negative, reflect all rows in \(\alpha\) and repeat, starting with the column sort. The lexicographically least of the resulting matrices, read row by row, is the normal form of the boundary cycle.

\section*{\place{counts}{Enumeration in genus at least two}4.\quad Enumeration in genus at least two}
\prose
\sub{Bounds on the divisor class}
Set \(l=2g-2\), \((u,v,w)=(m_1,m_2,m_3)\), and \(c=a-u-v-w\). The two equalities in Section~3 give
\[
 l=2(uv-w^2)+c(2u+2v-w)+c^2+\sum_{i\ge3}m_i(w-m_i).
\]
Every term on the right is nonnegative. If \(c>0\), then \(a\le l\). If \(c=0,\ u>w\), then \(2w(u-w)\le l\), so \(a\le3l\). If \(c=0,\ u=w\), then \(l>0\) implies that \(0<m_i<w\) for some index, so \(w-1\le l\). Thus it suffices to consider partitions of \(3a\) with \(a\le3(l+1)\). We obtain 2, 5, 7, and 10 classes \(L\) in genera 2, 3, 4, and 5, respectively.

\sub{Enumeration of boundary cycles}
For each \(L\), we decompose \(D=3H-\sum E_i\) as a sum \(D_1+\cdots+D_n\) of elements of \(L^\perp\). For \(n=1\), we take \(D_1=D\). For \(n\ge2\), the intersection number of two distinct components is the number of times they are adjacent in the cycle, and
\[
 b_j=-D\cdot D_j=-2-D_j^2\ge0,\qquad \sum_j b_j=-D^2.
\]
Since \(L^\perp\) is negative definite, only finitely many classes have self-intersection in this range. The intersection matrix of the cycle is negative definite, so \(n\le r\). We form chains of these classes with intersection number 1 for adjacent components and 0 for all other pairs. Subtracting the sum of the chain from \(D\) gives the final component. For a chain of length 1, its intersection number with the final component must be 2. Reducing the cycles that satisfy the intersection conditions to the normal form of Section~3 gives 57, 225, 560, and 1535 possibilities in genera 2, 3, 4, and 5, respectively.

\sub{Construction of representatives}
For every pair on this list we constructed a totally positive seed realizing it. In genera 4 and 5 we used the construction of a toric model by blowing up nodes of the boundary \cite[Proposition~1.3]{GrossHackingKeel2015}. After at most three such blowups, choose mutually orthogonal classes among \(E_i,\ H-E_i-E_j\ (i<j)\) that meet \(L\) positively and every boundary component nonnegatively. If contracting these classes gives a smooth complete fan, take for each class \(E\) the primitive generator \(v_i\) of the ray corresponding to the boundary component meeting \(E\), with weight \(d_i=L\cdot E\). Applying the criterion of Section~3 to the representatives in genera 2 through 5 recovers each pair of a reduced class \(L\) and a boundary normal form on the list exactly once.

By the genus formula in Section~2, setting \(k=\gcd_i d_i\) gives \(k^2\mid(g-1)\). Of the 1535 classes of genus 5, 1478 have \(k=1\), and the remaining 57 are obtained by doubling all the weights of each genus 2 representative.

\begingroup
\newcommand{\sixdimid}{3-217}
\section*{\place{sixdim}{A worked example of a toric q-connection}5.\quad A worked example of a toric \(q\)-connection}
\prose
For one example in the catalogue, we construct a \(q\)-connection from the toric data and compute its time evolution explicitly. We will discuss the general theory of toric \(q\)-connections in a separate paper.

\sub{Rank and singularities}
\newcommand{\connectionfigure}{%
\rays{184}{\gridline{0}{(95.11,25.00)(95.11,159.00)}%
    \gridline{1}{(110.00,25.00)(110.00,159.00)}%
    \gridline{0}{(124.89,25.00)(124.89,159.00)}%
    \gridline{0}{(95.11,25.00)(124.89,25.00)}%
    \gridline{0}{(95.11,39.89)(124.89,39.89)}%
    \gridline{0}{(95.11,54.78)(124.89,54.78)}%
    \gridline{0}{(95.11,69.67)(124.89,69.67)}%
    \gridline{1}{(95.11,84.56)(124.89,84.56)}%
    \gridline{0}{(95.11,99.44)(124.89,99.44)}%
    \gridline{0}{(95.11,114.33)(124.89,114.33)}%
    \gridline{0}{(95.11,129.22)(124.89,129.22)}%
    \gridline{0}{(95.11,144.11)(124.89,144.11)}%
    \gridline{0}{(95.11,159.00)(124.89,159.00)}%
    \put(95.11,39.89){\gridpoint}%
    \put(95.11,54.78){\gridpoint}%
    \put(95.11,69.67){\gridpoint}%
    \put(95.11,84.56){\gridpoint}%
    \put(95.11,99.44){\gridpoint}%
    \put(95.11,114.33){\gridpoint}%
    \put(95.11,129.22){\gridpoint}%
    \put(95.11,144.11){\gridpoint}%
    \put(110.00,25.00){\gridpoint}%
    \put(110.00,39.89){\gridpoint}%
    \put(110.00,54.78){\gridpoint}%
    \put(110.00,84.56){\gridpoint}%
    \put(110.00,99.44){\gridpoint}%
    \put(110.00,114.33){\gridpoint}%
    \put(110.00,129.22){\gridpoint}%
    \put(110.00,144.11){\gridpoint}%
    \put(110.00,159.00){\gridpoint}%
    \put(124.89,25.00){\gridpoint}%
    \put(124.89,39.89){\gridpoint}%
    \put(124.89,54.78){\gridpoint}%
    \put(124.89,69.67){\gridpoint}%
    \put(124.89,99.44){\gridpoint}%
    \put(124.89,114.33){\gridpoint}%
    \put(124.89,129.22){\gridpoint}%
    \put(124.89,144.11){\gridpoint}%
    \put(124.89,159.00){\gridpoint}%
    \Line(110.00,84.56)(118.89,84.56)\polygon*(124.89,84.56)(118.89,87.11)(118.89,82.01)%
    \Line(110.00,84.56)(96.29,153.12)\polygon*(95.11,159.00)(93.79,152.62)(98.79,153.62)%
    \Line(110.00,84.56)(96.57,30.82)\polygon*(95.11,25.00)(99.04,30.20)(94.09,31.44)%
    \Line(110.00,84.56)(110.00,75.67)\polygon*(110.00,69.67)(112.55,75.67)(107.45,75.67)%
    \put(110.00,84.56){\color{ink}\circle*{5}}%
%
    \beads{133.64}{84.56}{0}{2}%
%
    \beads{93.38}{167.63}{0}{1}%
%
    \beads{95.11}{16.25}{0}{1}%
%
    \beads{116.99}{62.67}{0}{1}}}
\newcommand{\connectionpolygon}{%
\polypic{66.0}{153.0}{{\color{mist!54}\polygon*(4.00,4.00)(62.00,4.00)(33.00,149.00)(4.00,33.00)}{\color{guide}\put(-25.00,4.00){\circle*{1.75}}\put(-25.00,33.00){\circle*{1.75}}\put(-25.00,62.00){\circle*{1.75}}\put(-25.00,91.00){\circle*{1.75}}\put(-25.00,120.00){\circle*{1.75}}\put(-25.00,149.00){\circle*{1.75}}\put(4.00,62.00){\circle*{1.75}}\put(4.00,91.00){\circle*{1.75}}\put(4.00,120.00){\circle*{1.75}}\put(4.00,149.00){\circle*{1.75}}\put(62.00,33.00){\circle*{1.75}}\put(62.00,62.00){\circle*{1.75}}\put(62.00,91.00){\circle*{1.75}}\put(62.00,120.00){\circle*{1.75}}\put(62.00,149.00){\circle*{1.75}}\put(91.00,4.00){\circle*{1.75}}\put(91.00,33.00){\circle*{1.75}}\put(91.00,62.00){\circle*{1.75}}\put(91.00,91.00){\circle*{1.75}}\put(91.00,120.00){\circle*{1.75}}\put(91.00,149.00){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,4.00)(62.00,4.00)(33.00,149.00)(4.00,33.00)}{\color{ink}\put(33.00,33.00){\circle*{2.45}}\put(33.00,62.00){\circle*{2.45}}\put(33.00,91.00){\circle*{2.45}}\put(33.00,120.00){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,33.00){\circle*{2.65}}\put(33.00,4.00){\circle*{2.65}}\put(33.00,149.00){\circle*{2.65}}\put(62.00,4.00){\circle*{2.65}}}{\color{weight}}}}
\newcommand{\connectionboundary}{%
\boundarypic{\cbezier(36.00,36.00)(36.00,46.49)(56.15,55.00)(81.00,55.00)\cbezier(81.00,55.00)(105.85,55.00)(126.00,46.49)(126.00,36.00)\cbezier(126.00,36.00)(126.00,25.51)(105.85,17.00)(81.00,17.00)\cbezier(81.00,17.00)(56.15,17.00)(36.00,25.51)(36.00,36.00)%
  \vertex{36.0}{36.0}{4}{23.0}{36.0}{1}%
  \vertex{47.04}{48.47}{4}{41.36}{60.16}{1}%
  \vertex{63.78}{53.55}{2}{61.54}{66.36}{1}%
  \vertex{81.0}{55.0}{2}{81.0}{68.0}{0}%
  \vertex{98.58}{53.49}{2}{100.88}{66.29}{0}%
  \vertex{115.22}{48.34}{2}{120.98}{59.99}{0}%
  \vertex{126.0}{36.0}{2}{139.0}{36.0}{0}%
  \vertex{114.96}{23.53}{2}{120.64}{11.84}{0}%
  \vertex{98.22}{18.45}{2}{100.46}{5.64}{0}%
  \vertex{81.0}{17.0}{2}{81.0}{4.0}{0}%
  \vertex{63.42}{18.51}{2}{61.12}{5.71}{0}%
  \vertex{46.78}{23.66}{2}{41.02}{12.01}{1}}}
We read off the local conditions on a \(q\)-connection from the toric data in the catalogue, namely the pairs \((v_i,d_i)_{i\in I}\) of primitive vectors and weights. Choose a representative of the mutation class and lattice coordinates, and write \(v_i=(a_i,b_i)\). The rank is
\[
 r=\sum_{a_i>0}a_i d_i=\sum_{a_i<0}(-a_i)d_i.
\]
The two sums are equal because \(\sum_i d_iv_i=0\).
We interpret the directions as in the example of Jimbo and Sakai on page~1 (\caseid{1-004}).
\begin{itemize}\setlength\itemsep{2pt}\setlength\parskip{0pt}
\item The right half-plane (\(a_i>0\)) represents the local data at \(x=0\), and the left half-plane (\(a_i<0\)) those at \(x=\infty\) (the vectors \((1,0)\) and \((-1,k)\) in the Fuchsian case, and one ray for each slope at an irregular singularity).
\item The \(y\)-axis (\(a_i=0\)) represents the zeros and poles at finite points \(x\in\C^\times\). A vertex of weight \(d\) at \((0,-1)\) represents a zero with \(d\) local factors \(x-p\), and a vertex of weight \(d\) at \((0,1)\) represents a pole with \(d\) factors \((x-p)^{-1}\).
\end{itemize}
Setting \(v_k=(0,-1)\) and \(d_k=d\) in the mutation formula of Section~2 gives \(v'_k=(0,1)\) and \(d'_k=r-d\). This corresponds to dividing \(A(x)\) by \(x-p\). The degrees at the origin are unchanged, and each exponent of \(x\) at infinity decreases by 1.

Consider \caseid{\sixdimid} as an example. Mutating at the vertex corresponding to the rightward arrow on the plate and changing the lattice coordinates by \((u,w)\mapsto(-w,u+3w)\) gives the following representative.
\par\medskip
\noindent\hbox to\linewidth{%
  \begin{minipage}[c]{125pt}\centering
  \makebox[\linewidth][c]{\connectionfigure}
  \end{minipage}\hfil
  \begin{minipage}[c]{116pt}\centering
  \connectionpolygon
  \end{minipage}\hfil
  \begin{minipage}[c]{196pt}\centering
  \(g=3\qquad m=4\qquad s=1\)\par\medskip
  \(L=(5;3,1^{12})\qquad L^2=4\)\par\medskip
  \(\rho=14\qquad n=12\)\par\bigskip
  \connectionboundary\par\bigskip
  \(\Phi=\varnothing\qquad R\simeq\langle92\rangle\)\par\medskip
  \(\operatorname{rk}R=1\qquad\det R=92\)
  \end{minipage}}
\par\medskip
The polygon in the center has four interior lattice points. Since its base corresponds to the single vertex of weight 2 on the rightward arrow in the figure on the left, the formula in Section~2 gives the genus \(g=4-\binom{2}{2}=3\).

\sub{Local conditions and period}
The rightward arrow in the figure on the left has first coordinate 1 and weight 2, so the rank is \(r=2\). Let \(c_1,c_2,c_3,c_4\in\C^\times\) be the coordinates of the centers of the blowups in the directions right, down, upper left, and lower left, respectively. Let \(X,Y\) be the torus coordinates and use \(X^{-b_i}Y^{a_i}\) as the coordinate on the boundary component corresponding to the arrow \((a_i,b_i)\). Since the first two coordinates are \(Y,X\), we can use the torus action to normalize \(c_1=c_2=1\). Since \(\sum_i d_iv_i=0\), this action preserves the period
\[
 q=\prod_i(-1/c_i)^{d_i}=-\frac{1}{c_3c_4}.
\]
Henceforth let \(q\) have infinite order. The rightward arrow represents the eigenvalue \(c_1^{-1}=1\) of multiplicity 2 at the origin, and the downward arrow represents the simple zero \(x=c_2=1\) of the determinant. The second coordinates of the two arrows \((-1,5),(-1,-4)\) on the left give the degrees of the leading terms at infinity. Thus, setting \(t=1/c_3\), we find that the leading terms after formal diagonalization are
\[
 c_3x^5=x^5/t,\qquad c_4x^{-4}=-tx^{-4}/q.
\]
Choosing the period-preserving deformation \((c_3,c_4)\mapsto(c_3/q,qc_4)\) gives the time evolution \(t\mapsto qt\).

\sub{Construction of the coefficient matrix}
We construct a \(q\)-connection on \(V=\mathcal O\oplus\mathcal O(1)\). On the finite chart write the linear system as \(\Psi(qx,t)=A(x,t)\Psi(x,t)\). We impose \(A(0,t)=I\) at the origin, and since the only singularity on the finite chart is a simple zero at \(x=1\), we have \(\det A(x,t)=1-x\).

With \(D(x)=\operatorname{diag}(1,x)\), the coefficient matrix at infinity satisfies
\[
 A_\infty(x,t)=D(qx)^{-1}A(x,t)D(x),\qquad
 \det A_\infty(x,t)=\frac{1-x}{q}.
\]
If the leading term of the first component is \(x^5/t\), then the leading term of the second component is \((-x/q)/(x^5/t)=-tx^{-4}/q\).

\sub{Six-dimensional time evolution}
If \(A_\infty\) has a pole of order 5, then \(A_{12}\) has degree at most four. For general \(A\), a constant diagonal transformation makes \(A_{12}\) a monic quartic. Moreover, a transformation by the automorphism \(\left(\begin{smallmatrix}1&0\\h(x)&1\end{smallmatrix}\right)\) of \(V\) allows us to add \(h(qx)A_{12}\) to \(A_{22}\), so we choose \(h\) of degree at most one to make \(A_{22}\) of degree at most three. We therefore write
\[
 A(x,t)=\begin{pmatrix}A_{11}(x,t)&xF(x,t)\\ A_{21}(x,t)&G(x,t)\end{pmatrix},
 \qquad
 \begin{aligned}
 F(x,t)&=x^3+f_2(t)x^2+f_1(t)x+f_0(t),\\
 G(x,t)&=1+g_1(t)x+g_2(t)x^2+g_3(t)x^3.
 \end{aligned}
\]
The determinant shows that \(A_{21}\) has degree at most four. Setting the coefficient of degree five in \(A_{11}\) equal to \(1/t\) to match the prescribed leading term gives \(\left(\begin{smallmatrix}1/t&1\\0&0\end{smallmatrix}\right)\) as the coefficient of degree five in \(A_\infty\). Since the eigenvalues are \(1/t,0\), we can diagonalize this coefficient by a constant matrix and then eliminate the off-diagonal terms successively, obtaining a formal diagonalization by an element of \(\mathrm{GL}_2(\C[[x^{-1}]])\).

We can recover \(A\) from the six coefficients \(f_i(t),g_j(t)\). The term of degree eight in the determinant gives \(g_3(t)/t\) as the coefficient of degree four in \(A_{21}\), and we have \(A_{21}(0,t)=0\) and
\[
 xF(x,t)A_{21}(x,t)=x-1\qquad\text{for } G(x,t)=0.
\]
Thus the values at the three zeros of \(G(x,t)\) and at the origin determine \(A_{21}\), and the determinant then determines \(A_{11}\). In what follows we consider general initial values for which the zeros used in interpolation are simple and the denominators do not vanish.

Following Nagao and Yamada \cite[Equation~(3.4)]{NagaoYamada2017}, we express the time evolution at the zeros of \(F,G\) as
\begin{equation}
\begin{aligned}
 G(x,t)G(x,t/q)&=1-x &&\text{for } F(x,t)=0,\\
 g_3(t)x^2F(x,t)F(x,qt)&=t(x-1) &&\text{for } G(x,t)=0 .
\end{aligned}\label{eq:six-time}
\end{equation}
The second equation specifies the values of \(F(x,qt)\) at the three zeros of \(G(x,t)\). Since the leading coefficient is 1, interpolation determines \(F(x,qt)\). Next, replacing \(t\) by \(qt\) in the first equation determines \(G(x,qt)\) from its values at the zeros of \(F(x,qt)\) and the condition \(G(0,qt)=1\). For the reverse evolution, it suffices to start with the first equation. These interpolations are rational in the coefficients, and the time evolution defines a birational map.

\sub{Lax pair}
We augment the linear system with the time evolution equation \(\Psi(x,qt)=B(x,t)\Psi(x,t)\). To express the coefficient matrices, set
\[
 \beta(t)=\frac{g_3(t)}{t},\qquad
 P(x,t)=\frac{1}{t}\left(x+f_2(t)-\frac{g_2(t)}{g_3(t)}\right).
\]
Then, if we set
\[
 A(x,t)=\begin{pmatrix}
 xP(x,t)F(x,qt)+G(x,qt)&xF(x,t)\\
 \beta(t)xF(x,qt)&G(x,t)
 \end{pmatrix},\qquad
 B(x,t)=\begin{pmatrix}0&1\\ \beta(t)&-P(x/q,t)\end{pmatrix},
\]
it follows under \eqref{eq:six-time} that \(\det A(x,t)=1-x\) and that the compatibility condition
\[
 A(x,qt)B(x,t)=B(qx,t)A(x,t)
\]
holds.

Indeed, expanding the determinant gives
\[
 \det A(x,t)=G(x,t)G(x,qt)+xF(x,qt)\bigl(P(x,t)G(x,t)-\beta(t)xF(x,t)\bigr).
\]
By the choice of \(P\) and \(\beta\), the right-hand side has degree at most 6. By \eqref{eq:six-time}, it agrees with \(1-x\) at the zeros of \(G(x,t)\) and \(F(x,qt)\) and at the origin, so the two are identically equal.

Next, \(B(qx,t)A(x,t)B(x,t)^{-1}\) and \(A(x,qt)\) have the same right column, determinant, and value at the origin. Both lower left entries are quartic with leading coefficient \(\beta(qt)\). Thus their difference is a polynomial of degree at most three that vanishes at the three zeros of \(G(x,qt)\) and at the origin, and the two matrices agree.
\endgroup

\setlength\parindent{1.35em}
\section*{\place{known}{Comparison with known systems}6.\quad Correspondence with known higher-dimensional \(q\)-Painlevé systems}
\prose
We compare known systems with the catalogue by means of their local data. The table gives the rank of the linear system used for each figure.

\begin{center}
\renewcommand{\arraystretch}{1.28}
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lccccccc@{}}
\hline
System & Rank & \(g=1\) & \(g=2\) & \(g=3\) & \(g=4\) & \(g=5\) & Fig. \\ \hline
\(q\)-Garnier \cite{Sakai2005} & \(2\) &
  \caseid{1-004} & \caseid{2-018} & \caseid{3-171} & \caseid{4-489} & \caseid{5-1445} & \hyperlink{kfig1}{\textcolor{link}{Fig.~1}} \\
\(q\)-Fuji--Suzuki \cite{Suzuki2011,Suzuki2016} & \(2g{+}2\) &
  \caseid{1-004} & \caseid{2-018} & \caseid{3-171} & \caseid{4-489} & \caseid{5-1445} & \hyperlink{kfig2}{\textcolor{link}{Fig.~2}} \\
\(q\)-Sasano \cite{Masuda2015} & \(2g\) &
  \caseid{1-004} & \caseid{2-017} & \caseid{3-170} & \caseid{4-488} & \caseid{5-1444} & \hyperlink{kfig3}{\textcolor{link}{Fig.~3}} \\
Matrix \(q\)-\(P_{\mathrm{VI}}\) \cite{Kawakami2020} & \(2g\) &
  \caseid{1-004} & \caseid{2-005} & \caseid{3-004} & \caseid{4-004} & \caseid{5-0004} & \hyperlink{kfig4}{\textcolor{link}{Fig.~4}} \\
Matrix \(q\)-\(P_{\mathrm{V}}\) \cite{Kawakami2023} & \(2g\) &
  \caseid{1-005} & \caseid{2-006} & \caseid{3-005} & \caseid{4-005} & \caseid{5-0005} & \hyperlink{kfig5}{\textcolor{link}{Fig.~5}} \\
Generalized \(q\)-Garnier \((4,1)\) \cite[\S3]{Suzuki2021} & \(4\) &
  --- & --- & \caseid{3-072} & --- & --- & \hyperlink{kfig6}{\textcolor{link}{Fig.~6}} \\
Generalized \(q\)-Garnier \((3,2)\) \cite[\S3]{Suzuki2021} & \(6\) &
  --- & --- & --- & \caseid{4-222} & --- & \hyperlink{kfig6}{\textcolor{link}{Fig.~6}} \\ \hline
\end{tabular}
\end{center}

The change of lattice basis \((a,b)\mapsto (-(g+1)a-b,a)\) takes Figure~1 to Figure~2. The corresponding linear problems \cite[Eqs.~(14)--(16)]{Sakai2005}, \cite[Eq.~(2.2)]{Suzuki2016} are related by a \(q\)-Laplace transform \cite[\S5]{NagaoYamada2017}.

\begingroup
\setlength\parindent{0pt}
\newcommand{\kfigGarnier}{\begingroup\unitlength=1pt\begin{picture}(220,138)\color{direction}\linethickness{1.35pt}%
  \gridline{1}{(110.00,24.00)(110.00,114.00)}%
  \gridline{1}{(70.00,54.00)(150.00,54.00)}%
  \Line(110.00,54.00)(140.00,54.00)\polygon*(146.00,54.00)(140.00,56.60)(140.00,51.40)%
  \Line(110.00,54.00)(80.98,104.79)\polygon*(78.00,110.00)(78.72,103.50)(83.23,106.08)%
  \Line(110.00,54.00)(110.00,32.00)\polygon*(110.00,26.00)(112.60,32.00)(107.40,32.00)%
  \put(110,54){\color{ink}\circle*{5}}%
  \put(155.75,54.00){\color{weight}\circle*{4.45}}%
  \put(164.25,54.00){\color{weight}\circle*{4.45}}%
  \put(73.75,121.00){\color{weight}\circle*{4.45}}%
  \put(82.25,121.00){\color{weight}\circle*{4.45}}%
  \put(70.00,106.00){\makebox(0,0)[r]{\color{ink}\scriptsize\((-1,\,g{+}1)\)}}%
  \put(93.50,16.00){\color{weight}\circle*{4.45}}%
  \put(101.50,16.00){\color{weight}\circle*{4.45}}%
  \put(112.50,16.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(123.50,16.00){\color{weight}\circle*{4.45}}%
  \put(110.00,6.00){\makebox(0,0){\color{ink}\scriptsize \(2g{+}2\)\,vertices}}\end{picture}\endgroup}
\newcommand{\kfigFST}{\begingroup\unitlength=1pt\begin{picture}(220,138)\color{direction}\linethickness{1.35pt}%
  \gridline{1}{(110.00,29.00)(110.00,105.00)}%
  \gridline{1}{(48.00,63.00)(150.00,63.00)}%
  \Line(110.00,63.00)(140.00,63.00)\polygon*(146.00,63.00)(140.00,65.60)(140.00,60.40)%
  \Line(110.00,63.00)(59.21,92.02)\polygon*(54.00,95.00)(57.92,89.77)(60.50,94.28)%
  \Line(110.00,63.00)(110.00,35.00)\polygon*(110.00,29.00)(112.60,35.00)(107.40,35.00)%
  \put(110,63){\color{ink}\circle*{5}}%
  \put(156.50,63.00){\color{weight}\circle*{4.45}}%
  \put(164.50,63.00){\color{weight}\circle*{4.45}}%
  \put(175.50,63.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(186.50,63.00){\color{weight}\circle*{4.45}}%
  \put(173.00,53.00){\makebox(0,0){\color{ink}\scriptsize \(2g{+}2\)\,vertices}}%
  \put(44.75,106.00){\color{weight}\circle*{4.45}}%
  \put(53.25,106.00){\color{weight}\circle*{4.45}}%
  \put(52.00,81.00){\makebox(0,0){\color{ink}\scriptsize\((-g{-}1,\,1)\)}}%
  \put(105.75,18.00){\color{weight}\circle*{4.45}}%
  \put(114.25,18.00){\color{weight}\circle*{4.45}}\end{picture}\endgroup}
\newcommand{\kfigSasano}{\begingroup\unitlength=1pt\begin{picture}(220,138)\color{direction}\linethickness{1.35pt}%
  \gridline{0}{(78.00,37.00)(78.00,101.00)}%
  \gridline{0}{(142.00,37.00)(142.00,101.00)}%
  \gridline{0}{(78.00,37.00)(142.00,37.00)}%
  \gridline{0}{(78.00,101.00)(142.00,101.00)}%
  \gridline{1}{(110.00,37.00)(110.00,101.00)}%
  \gridline{1}{(78.00,69.00)(142.00,69.00)}%
  \put(78.00,37.00){\gridpoint}%
  \put(78.00,69.00){\gridpoint}%
  \put(78.00,101.00){\gridpoint}%
  \put(110.00,37.00){\gridpoint}%
  \put(110.00,69.00){\gridpoint}%
  \put(110.00,101.00){\gridpoint}%
  \put(142.00,37.00){\gridpoint}%
  \put(142.00,69.00){\gridpoint}%
  \put(142.00,101.00){\gridpoint}%
  \Line(110.00,69.00)(136.00,69.00)\polygon*(142.00,69.00)(136.00,71.60)(136.00,66.40)%
  \Line(110.00,69.00)(84.00,69.00)\polygon*(78.00,69.00)(84.00,66.40)(84.00,71.60)%
  \Line(110.00,69.00)(110.00,43.00)\polygon*(110.00,37.00)(112.60,43.00)(107.40,43.00)%
  \Line(110.00,69.00)(110.00,95.00)\polygon*(110.00,101.00)(107.40,95.00)(112.60,95.00)%
  \put(110,69){\color{ink}\circle*{5}}%
  \put(33.50,69.00){\color{weight}\circle*{4.45}}%
  \put(41.50,69.00){\color{weight}\circle*{4.45}}%
  \put(52.50,69.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(63.50,69.00){\color{weight}\circle*{4.45}}%
  \put(50.00,59.00){\makebox(0,0){\color{ink}\scriptsize \(2g\)\,vertices}}%
  {\color{weight}\linethickness{2pt}\Line(153.00,69.00)(158.80,69.00)\Line(169.20,69.00)(175.00,69.00)}%
  \put(164.00,69.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(153.00,69.00){\color{weight}\circle*{4.45}}%
  \put(175.00,69.00){\color{weight}\circle*{4.45}}%
  \put(164.00,59.50){\makebox(0,0){\color{ink}\scriptsize\(2g{-}1\)}}%
  \put(185.00,69.00){\color{weight}\circle*{4.45}}%
  {\color{weight}\linethickness{2pt}\Line(83.00,27.00)(88.80,27.00)\Line(99.20,27.00)(105.00,27.00)}%
  \put(94.00,27.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(83.00,27.00){\color{weight}\circle*{4.45}}%
  \put(105.00,27.00){\color{weight}\circle*{4.45}}%
  \put(94.00,17.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(115.00,27.00)(120.80,27.00)\Line(131.20,27.00)(137.00,27.00)}%
  \put(126.00,27.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(115.00,27.00){\color{weight}\circle*{4.45}}%
  \put(137.00,27.00){\color{weight}\circle*{4.45}}%
  \put(126.00,17.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(83.00,111.00)(88.80,111.00)\Line(99.20,111.00)(105.00,111.00)}%
  \put(94.00,111.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(83.00,111.00){\color{weight}\circle*{4.45}}%
  \put(105.00,111.00){\color{weight}\circle*{4.45}}%
  \put(94.00,120.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(115.00,111.00)(120.80,111.00)\Line(131.20,111.00)(137.00,111.00)}%
  \put(126.00,111.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(115.00,111.00){\color{weight}\circle*{4.45}}%
  \put(137.00,111.00){\color{weight}\circle*{4.45}}%
  \put(126.00,120.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}\end{picture}\endgroup}
\newcommand{\kfigMatPVI}{\begingroup\unitlength=1pt\begin{picture}(220,138)\color{direction}\linethickness{1.35pt}%
  \gridline{0}{(83.00,27.00)(83.00,108.00)}%
  \gridline{0}{(137.00,27.00)(137.00,108.00)}%
  \gridline{0}{(83.00,27.00)(137.00,27.00)}%
  \gridline{0}{(83.00,81.00)(137.00,81.00)}%
  \gridline{0}{(83.00,108.00)(137.00,108.00)}%
  \gridline{1}{(110.00,27.00)(110.00,108.00)}%
  \gridline{1}{(83.00,54.00)(137.00,54.00)}%
  \put(83.00,27.00){\gridpoint}%
  \put(83.00,54.00){\gridpoint}%
  \put(83.00,81.00){\gridpoint}%
  \put(83.00,108.00){\gridpoint}%
  \put(110.00,27.00){\gridpoint}%
  \put(110.00,54.00){\gridpoint}%
  \put(110.00,81.00){\gridpoint}%
  \put(110.00,108.00){\gridpoint}%
  \put(137.00,27.00){\gridpoint}%
  \put(137.00,54.00){\gridpoint}%
  \put(137.00,81.00){\gridpoint}%
  \put(137.00,108.00){\gridpoint}%
  \Line(110.00,54.00)(131.00,54.00)\polygon*(137.00,54.00)(131.00,56.60)(131.00,51.40)%
  \Line(110.00,54.00)(85.68,102.63)\polygon*(83.00,108.00)(83.36,101.47)(88.01,103.80)%
  \Line(110.00,54.00)(110.00,33.00)\polygon*(110.00,27.00)(112.60,33.00)(107.40,33.00)%
  \put(110,54){\color{ink}\circle*{5}}%
  {\color{weight}\linethickness{2pt}\Line(148.00,60.50)(153.80,60.50)\Line(164.20,60.50)(170.00,60.50)}%
  \put(159.00,60.50){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(148.00,60.50){\color{weight}\circle*{4.45}}%
  \put(170.00,60.50){\color{weight}\circle*{4.45}}%
  \put(175.00,60.50){\makebox(0,0)[l]{\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(148.00,47.50)(153.80,47.50)\Line(164.20,47.50)(170.00,47.50)}%
  \put(159.00,47.50){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(148.00,47.50){\color{weight}\circle*{4.45}}%
  \put(170.00,47.50){\color{weight}\circle*{4.45}}%
  \put(175.00,47.50){\makebox(0,0)[l]{\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(46.00,119.00)(51.80,119.00)\Line(62.20,119.00)(68.00,119.00)}%
  \put(57.00,119.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(46.00,119.00){\color{weight}\circle*{4.45}}%
  \put(68.00,119.00){\color{weight}\circle*{4.45}}%
  \put(57.00,128.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(78.00,119.00)(83.80,119.00)\Line(94.20,119.00)(100.00,119.00)}%
  \put(89.00,119.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(78.00,119.00){\color{weight}\circle*{4.45}}%
  \put(100.00,119.00){\color{weight}\circle*{4.45}}%
  \put(89.00,128.50){\makebox(0,0){\color{ink}\scriptsize\(g{-}1\)}}%
  \put(110.00,119.00){\color{weight}\circle*{4.45}}%
  {\color{weight}\linethickness{2pt}\Line(51.00,17.00)(56.80,17.00)\Line(67.20,17.00)(73.00,17.00)}%
  \put(62.00,17.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(51.00,17.00){\color{weight}\circle*{4.45}}%
  \put(73.00,17.00){\color{weight}\circle*{4.45}}%
  \put(62.00,7.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(83.00,17.00)(88.80,17.00)\Line(99.20,17.00)(105.00,17.00)}%
  \put(94.00,17.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(83.00,17.00){\color{weight}\circle*{4.45}}%
  \put(105.00,17.00){\color{weight}\circle*{4.45}}%
  \put(94.00,7.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(115.00,17.00)(120.80,17.00)\Line(131.20,17.00)(137.00,17.00)}%
  \put(126.00,17.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(115.00,17.00){\color{weight}\circle*{4.45}}%
  \put(137.00,17.00){\color{weight}\circle*{4.45}}%
  \put(126.00,7.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(147.00,17.00)(152.80,17.00)\Line(163.20,17.00)(169.00,17.00)}%
  \put(158.00,17.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(147.00,17.00){\color{weight}\circle*{4.45}}%
  \put(169.00,17.00){\color{weight}\circle*{4.45}}%
  \put(158.00,7.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}\end{picture}\endgroup}
\newcommand{\kfigMatPV}{\begingroup\unitlength=1pt\begin{picture}(220,138)\color{direction}\linethickness{1.35pt}%
  \gridline{0}{(83.00,27.00)(83.00,108.00)}%
  \gridline{0}{(137.00,27.00)(137.00,108.00)}%
  \gridline{0}{(83.00,27.00)(137.00,27.00)}%
  \gridline{0}{(83.00,81.00)(137.00,81.00)}%
  \gridline{0}{(83.00,108.00)(137.00,108.00)}%
  \gridline{1}{(110.00,27.00)(110.00,108.00)}%
  \gridline{1}{(83.00,54.00)(137.00,54.00)}%
  \put(83.00,27.00){\gridpoint}%
  \put(83.00,54.00){\gridpoint}%
  \put(83.00,81.00){\gridpoint}%
  \put(83.00,108.00){\gridpoint}%
  \put(110.00,27.00){\gridpoint}%
  \put(110.00,54.00){\gridpoint}%
  \put(110.00,81.00){\gridpoint}%
  \put(110.00,108.00){\gridpoint}%
  \put(137.00,27.00){\gridpoint}%
  \put(137.00,54.00){\gridpoint}%
  \put(137.00,81.00){\gridpoint}%
  \put(137.00,108.00){\gridpoint}%
  \Line(110.00,54.00)(131.00,54.00)\polygon*(137.00,54.00)(131.00,56.60)(131.00,51.40)%
  \Line(110.00,54.00)(85.68,102.63)\polygon*(83.00,108.00)(83.36,101.47)(88.01,103.80)%
  \Line(110.00,54.00)(87.24,76.76)\polygon*(83.00,81.00)(85.40,74.92)(89.08,78.60)%
  \Line(110.00,54.00)(110.00,33.00)\polygon*(110.00,27.00)(112.60,33.00)(107.40,33.00)%
  \put(110,54){\color{ink}\circle*{5}}%
  {\color{weight}\linethickness{2pt}\Line(148.00,60.50)(153.80,60.50)\Line(164.20,60.50)(170.00,60.50)}%
  \put(159.00,60.50){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(148.00,60.50){\color{weight}\circle*{4.45}}%
  \put(170.00,60.50){\color{weight}\circle*{4.45}}%
  \put(175.00,60.50){\makebox(0,0)[l]{\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(148.00,47.50)(153.80,47.50)\Line(164.20,47.50)(170.00,47.50)}%
  \put(159.00,47.50){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(148.00,47.50){\color{weight}\circle*{4.45}}%
  \put(170.00,47.50){\color{weight}\circle*{4.45}}%
  \put(175.00,47.50){\makebox(0,0)[l]{\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(62.00,119.00)(67.80,119.00)\Line(78.20,119.00)(84.00,119.00)}%
  \put(73.00,119.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(62.00,119.00){\color{weight}\circle*{4.45}}%
  \put(84.00,119.00){\color{weight}\circle*{4.45}}%
  \put(73.00,128.50){\makebox(0,0){\color{ink}\scriptsize\(g{-}1\)}}%
  \put(94.00,119.00){\color{weight}\circle*{4.45}}%
  {\color{weight}\linethickness{2pt}\Line(50.00,81.00)(55.80,81.00)\Line(66.20,81.00)(72.00,81.00)}%
  \put(61.00,81.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(50.00,81.00){\color{weight}\circle*{4.45}}%
  \put(72.00,81.00){\color{weight}\circle*{4.45}}%
  \put(45.00,81.00){\makebox(0,0)[r]{\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(67.00,17.00)(72.80,17.00)\Line(83.20,17.00)(89.00,17.00)}%
  \put(78.00,17.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(67.00,17.00){\color{weight}\circle*{4.45}}%
  \put(89.00,17.00){\color{weight}\circle*{4.45}}%
  \put(78.00,7.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(99.00,17.00)(104.80,17.00)\Line(115.20,17.00)(121.00,17.00)}%
  \put(110.00,17.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(99.00,17.00){\color{weight}\circle*{4.45}}%
  \put(121.00,17.00){\color{weight}\circle*{4.45}}%
  \put(110.00,7.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}%
  {\color{weight}\linethickness{2pt}\Line(131.00,17.00)(136.80,17.00)\Line(147.20,17.00)(153.00,17.00)}%
  \put(142.00,17.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(131.00,17.00){\color{weight}\circle*{4.45}}%
  \put(153.00,17.00){\color{weight}\circle*{4.45}}%
  \put(142.00,7.50){\makebox(0,0){\color{ink}\scriptsize\(g\)}}\end{picture}\endgroup}
\newcommand{\kfigGenGarnier}{\begingroup\unitlength=1pt\begin{picture}(220,138)\color{direction}\linethickness{1.35pt}%
  \gridline{1}{(110.00,29.00)(110.00,105.00)}%
  \gridline{1}{(48.00,63.00)(150.00,63.00)}%
  \Line(110.00,63.00)(140.00,63.00)\polygon*(146.00,63.00)(140.00,65.60)(140.00,60.40)%
  \Line(110.00,63.00)(59.21,92.02)\polygon*(54.00,95.00)(57.92,89.77)(60.50,94.28)%
  \Line(110.00,63.00)(110.00,35.00)\polygon*(110.00,29.00)(112.60,35.00)(107.40,35.00)%
  \put(110,63){\color{ink}\circle*{5}}%
  \put(156.50,63.00){\color{weight}\circle*{4.45}}%
  \put(164.50,63.00){\color{weight}\circle*{4.45}}%
  \put(175.50,63.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(186.50,63.00){\color{weight}\circle*{4.45}}%
  \put(173.00,53.00){\makebox(0,0){\color{ink}\scriptsize \(mn\)\,vertices}}%
  \put(32.50,106.00){\color{weight}\circle*{4.45}}%
  \put(40.50,106.00){\color{weight}\circle*{4.45}}%
  \put(51.50,106.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(62.50,106.00){\color{weight}\circle*{4.45}}%
  \put(49.00,116.00){\makebox(0,0){\color{ink}\scriptsize \(m\)\,vertices}}%
  \put(52.00,81.00){\makebox(0,0){\color{ink}\scriptsize\((-n,\,1)\)}}%
  \put(93.50,18.00){\color{weight}\circle*{4.45}}%
  \put(101.50,18.00){\color{weight}\circle*{4.45}}%
  \put(112.50,18.00){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}%
  \put(123.50,18.00){\color{weight}\circle*{4.45}}%
  \put(110.00,8.00){\makebox(0,0){\color{ink}\scriptsize \(m\)\,vertices}}\end{picture}\endgroup}

\begin{center}\footnotesize
\begingroup\unitlength=1pt\begin{picture}(8,7)\put(4,3){\color{weight}\circle*{4.45}}\end{picture}\endgroup\ vertex of weight 1\quad
\begingroup\unitlength=1pt\begin{picture}(28,7){\color{weight}\linethickness{2pt}\Line(3,3)(8.8,3)\Line(19.2,3)(25,3)}\put(14,3){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}\put(3,3){\color{weight}\circle*{4.45}}\put(25,3){\color{weight}\circle*{4.45}}\end{picture}\endgroup\ vertex, weight \(w\) shown (\(w=0\) omitted)\quad
\begingroup\unitlength=1pt\begin{picture}(36,7)\put(3,3){\color{weight}\circle*{4.45}}\put(11,3){\color{weight}\circle*{4.45}}\put(22,3){\makebox(0,0){\color{weight}\scriptsize\(\cdots\)}}\put(33,3){\color{weight}\circle*{4.45}}\end{picture}\endgroup\ weight-1 vertices, count shown
\end{center}
\vspace{4pt}
\newcommand{\kcell}[3]{%
  \begin{minipage}[t]{.485\linewidth}\centering
  \raisebox{10pt}[0pt][0pt]{\hypertarget{#1}{}}\scalebox{.80}{#2}\par\vspace{2pt}
  {\footnotesize #3}
  \end{minipage}}
\noindent
\kcell{kfig1}{\kfigGarnier}{\textbf{Figure~1.}\enspace \(q\)-Garnier}\hfill
\kcell{kfig2}{\kfigFST}{\textbf{Figure~2.}\enspace \(q\)-Fuji--Suzuki}\par\vspace{12pt}
\kcell{kfig3}{\kfigSasano}{\textbf{Figure~3.}\enspace \(q\)-Sasano}\hfill
\kcell{kfig4}{\kfigMatPVI}{\textbf{Figure~4.}\enspace Matrix \(q\)-\(P_{\mathrm{VI}}\)}\par\vspace{12pt}
\kcell{kfig5}{\kfigMatPV}{\textbf{Figure~5.}\enspace Matrix \(q\)-\(P_{\mathrm{V}}\)}\hfill
\kcell{kfig6}{\kfigGenGarnier}{\textbf{Figure~6.}\enspace Generalized \(q\)-Garnier \((m,n)\)}\par
\endgroup

\sub{Comparison with Rains's classification}
The Garnier series of Rains \cite[\S8.8]{Rains2025} (Equation~(8.76)) corresponds to \(L=(g+2;g,1^{2g+6})\) in this paper. The numbers of entries for \(g=2,3,4,5\) are \(46,61,78,97\), respectively, in agreement with the total number \((2g+8)+(g^2+8g+14)\) of types of symmetric and asymmetric \(q\)-difference equations conjectured by Rains. For the divisor class \(L=(3g;g^8,g-1,1)\) corresponding to the matrix Painlevé series, there are ten examples in each genus from 2 through 5, excluding \caseid{2-002}, which corresponds to a type excluded by Rains.

\section*{\place{related}{Related work}7.\quad Related work}
\prose
The data of a lattice polygon with a partition of the lattice length of each edge also appear in the study of five-dimensional superconformal field theories as generalized toric polygons \cite{AAB2025}. The formula for the rank of a generalized toric polygon \cite[Equations~(3.45)--(3.47)]{BBES2020} agrees with the genus formula in Section~2. Jefferson et al.\ \cite{JKKV2018} and Hayashi et al.\ \cite{HKLY2018} have studied the classification of rank-two theories, and Bhardwaj \cite{Bhardwaj2020} has discussed the classification up to rank three. The detailed correspondence between the mutation classes in this paper and these theories remains to be investigated.

\section*{\place{refs}{References}References}
\prose
\printbibliography[heading=none]

\par\bigskip
\noindent\begin{minipage}{\linewidth}\small
\textsc{Yuma Mizuno}\par
School of Mathematical Sciences, University College Cork, Ireland\par
Email address: \href{mailto:YMizuno@ucc.ie}{\texttt{YMizuno@ucc.ie}}
\end{minipage}

\ifwithplates
\clearpage
\input{overview}
\begingroup
\unitlength=1pt
\let\originalcircle\circle
\def\cachedot#1{%
  \expandafter\newbox\csname platedot#1\endcsname
  \expandafter\setbox\csname platedot#1\endcsname=\hbox{\originalcircle*{#1}}}
\forcsvlist{\cachedot}{1.75,2.25,2.45,2.65,3.8,4.45,5,5.5,11.5}
\def\platedot#1{%
  \ifcsname platedot#1\endcsname
    \expandafter\copy\csname platedot#1\endcsname
  \else\originalcircle*{#1}\fi}
\makeatletter
\def\circle{\@ifstar\platedot\originalcircle}
\makeatother
\charthead{1}{1-001}{1-002}{1}{5}
\specimen{1-001}{3;1^{9}}{10}{1}{\positive{{E_{8}}}{8}{1}{R\simeq {E_{8}}}}{11}{1}%
  {\rays{184}{\gridline{0}{(76.50,25.00)(76.50,159.00)}%
    \gridline{1}{(110.00,25.00)(110.00,159.00)}%
    \gridline{0}{(143.50,25.00)(143.50,159.00)}%
    \gridline{0}{(76.50,25.00)(143.50,25.00)}%
    \gridline{1}{(76.50,58.50)(143.50,58.50)}%
    \gridline{0}{(76.50,92.00)(143.50,92.00)}%
    \gridline{0}{(76.50,125.50)(143.50,125.50)}%
    \gridline{0}{(76.50,159.00)(143.50,159.00)}%
    \put(76.50,25.00){\gridpoint}%
    \put(76.50,58.50){\gridpoint}%
    \put(76.50,92.00){\gridpoint}%
    \put(76.50,125.50){\gridpoint}%
    \put(110.00,58.50){\gridpoint}%
    \put(110.00,92.00){\gridpoint}%
    \put(110.00,125.50){\gridpoint}%
    \put(110.00,159.00){\gridpoint}%
    \put(143.50,25.00){\gridpoint}%
    \put(143.50,92.00){\gridpoint}%
    \put(143.50,125.50){\gridpoint}%
    \put(143.50,159.00){\gridpoint}%
    \Line(110.00,58.50)(110.00,31.00)\polygon*(110.00,25.00)(112.55,31.00)(107.45,31.00)%
    \Line(110.00,58.50)(137.50,58.50)\polygon*(143.50,58.50)(137.50,61.05)(137.50,55.95)%
    \Line(110.00,58.50)(78.40,153.31)\polygon*(76.50,159.00)(75.98,152.50)(80.82,154.11)%
    \put(110.00,58.50){\color{ink}\circle*{5}}%
%
    \beads{88.75}{16.25}{0}{1}%
    \beads{97.25}{16.25}{0}{1}%
    \beads{105.75}{16.25}{0}{1}%
    \beads{114.25}{16.25}{0}{1}%
    \beads{122.75}{16.25}{0}{1}%
    \beads{131.25}{16.25}{0}{1}%
    \beads{101.50}{7.75}{0}{1}%
    \beads{110.00}{7.75}{0}{1}%
    \beads{118.50}{7.75}{0}{1}%
%
    \beads{152.25}{58.50}{0}{3}%
%
    \beads{68.19}{167.44}{0}{3}}}%
  {{\polypic{56.33333333333333}{153.0}{{\color{mist!54}\polygon*(4.00,149.00)(4.00,4.00)(52.33,4.00)}{\color{guide}\put(-12.11,4.00){\circle*{1.75}}\put(-12.11,20.11){\circle*{1.75}}\put(-12.11,36.22){\circle*{1.75}}\put(-12.11,52.33){\circle*{1.75}}\put(-12.11,68.44){\circle*{1.75}}\put(-12.11,84.56){\circle*{1.75}}\put(-12.11,100.67){\circle*{1.75}}\put(-12.11,116.78){\circle*{1.75}}\put(-12.11,132.89){\circle*{1.75}}\put(-12.11,149.00){\circle*{1.75}}\put(20.11,116.78){\circle*{1.75}}\put(20.11,132.89){\circle*{1.75}}\put(20.11,149.00){\circle*{1.75}}\put(36.22,68.44){\circle*{1.75}}\put(36.22,84.56){\circle*{1.75}}\put(36.22,100.67){\circle*{1.75}}\put(36.22,116.78){\circle*{1.75}}\put(36.22,132.89){\circle*{1.75}}\put(36.22,149.00){\circle*{1.75}}\put(52.33,20.11){\circle*{1.75}}\put(52.33,36.22){\circle*{1.75}}\put(52.33,52.33){\circle*{1.75}}\put(52.33,68.44){\circle*{1.75}}\put(52.33,84.56){\circle*{1.75}}\put(52.33,100.67){\circle*{1.75}}\put(52.33,116.78){\circle*{1.75}}\put(52.33,132.89){\circle*{1.75}}\put(52.33,149.00){\circle*{1.75}}\put(68.44,4.00){\circle*{1.75}}\put(68.44,20.11){\circle*{1.75}}\put(68.44,36.22){\circle*{1.75}}\put(68.44,52.33){\circle*{1.75}}\put(68.44,68.44){\circle*{1.75}}\put(68.44,84.56){\circle*{1.75}}\put(68.44,100.67){\circle*{1.75}}\put(68.44,116.78){\circle*{1.75}}\put(68.44,132.89){\circle*{1.75}}\put(68.44,149.00){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,149.00)(4.00,4.00)(52.33,4.00)}{\color{ink}\put(20.11,20.11){\circle*{2.45}}\put(20.11,36.22){\circle*{2.45}}\put(20.11,52.33){\circle*{2.45}}\put(20.11,68.44){\circle*{2.45}}\put(20.11,84.56){\circle*{2.45}}\put(36.22,20.11){\circle*{2.45}}\put(36.22,36.22){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,20.11){\circle*{2.65}}\put(4.00,36.22){\circle*{2.65}}\put(4.00,52.33){\circle*{2.65}}\put(4.00,68.44){\circle*{2.65}}\put(4.00,84.56){\circle*{2.65}}\put(4.00,100.67){\circle*{2.65}}\put(4.00,116.78){\circle*{2.65}}\put(4.00,132.89){\circle*{2.65}}\put(4.00,149.00){\circle*{2.65}}\put(20.11,4.00){\circle*{2.65}}\put(20.11,100.67){\circle*{2.65}}\put(36.22,4.00){\circle*{2.65}}\put(36.22,52.33){\circle*{2.65}}\put(52.33,4.00){\circle*{2.65}}}{\color{weight}\put(4.00,132.89){\circle*{3.8}}\put(4.00,116.78){\circle*{3.8}}\put(4.00,100.67){\circle*{3.8}}\put(4.00,84.56){\circle*{3.8}}\put(4.00,68.44){\circle*{3.8}}\put(4.00,52.33){\circle*{3.8}}\put(4.00,36.22){\circle*{3.8}}\put(4.00,20.11){\circle*{3.8}}}}}{\single\vertex{81}{22}{0}{81}{8}{0}}}
\specimen{1-002}{3;1^{9}}{10}{1}{\positive{{E_{7}}}{7}{2}{R\simeq {E_{7}}}}{10}{2}%
  {\rays{184}{\gridline{0}{(83.20,25.00)(83.20,159.00)}%
    \gridline{1}{(110.00,25.00)(110.00,159.00)}%
    \gridline{0}{(136.80,25.00)(136.80,159.00)}%
    \gridline{0}{(83.20,25.00)(136.80,25.00)}%
    \gridline{1}{(83.20,51.80)(136.80,51.80)}%
    \gridline{0}{(83.20,78.60)(136.80,78.60)}%
    \gridline{0}{(83.20,105.40)(136.80,105.40)}%
    \gridline{0}{(83.20,132.20)(136.80,132.20)}%
    \gridline{0}{(83.20,159.00)(136.80,159.00)}%
    \put(83.20,25.00){\gridpoint}%
    \put(83.20,51.80){\gridpoint}%
    \put(83.20,78.60){\gridpoint}%
    \put(83.20,105.40){\gridpoint}%
    \put(83.20,132.20){\gridpoint}%
    \put(110.00,51.80){\gridpoint}%
    \put(110.00,78.60){\gridpoint}%
    \put(110.00,105.40){\gridpoint}%
    \put(110.00,132.20){\gridpoint}%
    \put(110.00,159.00){\gridpoint}%
    \put(136.80,25.00){\gridpoint}%
    \put(136.80,78.60){\gridpoint}%
    \put(136.80,105.40){\gridpoint}%
    \put(136.80,132.20){\gridpoint}%
    \put(136.80,159.00){\gridpoint}%
    \Line(110.00,51.80)(110.00,31.00)\polygon*(110.00,25.00)(112.55,31.00)(107.45,31.00)%
    \Line(110.00,51.80)(130.80,51.80)\polygon*(136.80,51.80)(130.80,54.35)(130.80,49.25)%
    \Line(110.00,51.80)(84.66,153.18)\polygon*(83.20,159.00)(82.18,152.56)(87.13,153.80)%
    \put(110.00,51.80){\color{ink}\circle*{5}}%
%
    \beads{97.25}{16.25}{0}{1}%
    \beads{105.75}{16.25}{0}{1}%
    \beads{114.25}{16.25}{0}{1}%
    \beads{122.75}{16.25}{0}{1}%
    \beads{97.25}{7.75}{0}{1}%
    \beads{105.75}{7.75}{0}{1}%
    \beads{114.25}{7.75}{0}{1}%
    \beads{122.75}{7.75}{0}{1}%
%
    \beads{145.55}{51.80}{0}{2}%
%
    \beads{78.31}{167.57}{0}{2}}}%
  {{\polypic{44.25}{153.0}{{\color{mist!54}\polygon*(4.00,149.00)(4.00,4.00)(40.25,4.00)}{\color{guide}\put(-14.12,4.00){\circle*{1.75}}\put(-14.12,22.12){\circle*{1.75}}\put(-14.12,40.25){\circle*{1.75}}\put(-14.12,58.38){\circle*{1.75}}\put(-14.12,76.50){\circle*{1.75}}\put(-14.12,94.62){\circle*{1.75}}\put(-14.12,112.75){\circle*{1.75}}\put(-14.12,130.88){\circle*{1.75}}\put(-14.12,149.00){\circle*{1.75}}\put(22.12,94.62){\circle*{1.75}}\put(22.12,112.75){\circle*{1.75}}\put(22.12,130.88){\circle*{1.75}}\put(22.12,149.00){\circle*{1.75}}\put(40.25,22.12){\circle*{1.75}}\put(40.25,40.25){\circle*{1.75}}\put(40.25,58.38){\circle*{1.75}}\put(40.25,76.50){\circle*{1.75}}\put(40.25,94.62){\circle*{1.75}}\put(40.25,112.75){\circle*{1.75}}\put(40.25,130.88){\circle*{1.75}}\put(40.25,149.00){\circle*{1.75}}\put(58.38,4.00){\circle*{1.75}}\put(58.38,22.12){\circle*{1.75}}\put(58.38,40.25){\circle*{1.75}}\put(58.38,58.38){\circle*{1.75}}\put(58.38,76.50){\circle*{1.75}}\put(58.38,94.62){\circle*{1.75}}\put(58.38,112.75){\circle*{1.75}}\put(58.38,130.88){\circle*{1.75}}\put(58.38,149.00){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,149.00)(4.00,4.00)(40.25,4.00)}{\color{ink}\put(22.12,22.12){\circle*{2.45}}\put(22.12,40.25){\circle*{2.45}}\put(22.12,58.38){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,22.12){\circle*{2.65}}\put(4.00,40.25){\circle*{2.65}}\put(4.00,58.38){\circle*{2.65}}\put(4.00,76.50){\circle*{2.65}}\put(4.00,94.62){\circle*{2.65}}\put(4.00,112.75){\circle*{2.65}}\put(4.00,130.88){\circle*{2.65}}\put(4.00,149.00){\circle*{2.65}}\put(22.12,4.00){\circle*{2.65}}\put(22.12,76.50){\circle*{2.65}}\put(40.25,4.00){\circle*{2.65}}}{\color{weight}\put(4.00,130.88){\circle*{3.8}}\put(4.00,112.75){\circle*{3.8}}\put(4.00,94.62){\circle*{3.8}}\put(4.00,76.50){\circle*{3.8}}\put(4.00,58.38){\circle*{3.8}}\put(4.00,40.25){\circle*{3.8}}\put(4.00,22.12){\circle*{3.8}}}}}{\cbezier(68.50,36.00)(68.50,42.19)(74.10,47.20)(81.00,47.20)\cbezier(81.00,47.20)(87.90,47.20)(93.50,42.19)(93.50,36.00)\cbezier(93.50,36.00)(93.50,29.81)(87.90,24.80)(81.00,24.80)\cbezier(81.00,24.80)(74.10,24.80)(68.50,29.81)(68.50,36.00)\vertex{68.5}{36.0}{2}{55.5}{36.0}{0}\vertex{93.5}{35.9}{2}{106.5}{35.78}{0}}}
\clearpage
\charthead{1}{1-003}{1-004}{2}{5}
\specimen{1-003}{3;1^{9}}{10}{1}{\positive{{E_{6}}}{6}{3}{R\simeq {E_{6}}}}{9}{3}%
  {\rays{184}{\gridline{0}{(76.50,25.00)(76.50,159.00)}%
    \gridline{1}{(110.00,25.00)(110.00,159.00)}%
    \gridline{0}{(143.50,25.00)(143.50,159.00)}%
    \gridline{0}{(76.50,25.00)(143.50,25.00)}%
    \gridline{1}{(76.50,58.50)(143.50,58.50)}%
    \gridline{0}{(76.50,92.00)(143.50,92.00)}%
    \gridline{0}{(76.50,125.50)(143.50,125.50)}%
    \gridline{0}{(76.50,159.00)(143.50,159.00)}%
    \put(76.50,25.00){\gridpoint}%
    \put(76.50,58.50){\gridpoint}%
    \put(76.50,92.00){\gridpoint}%
    \put(76.50,125.50){\gridpoint}%
    \put(110.00,58.50){\gridpoint}%
    \put(110.00,92.00){\gridpoint}%
    \put(110.00,125.50){\gridpoint}%
    \put(110.00,159.00){\gridpoint}%
    \put(143.50,25.00){\gridpoint}%
    \put(143.50,92.00){\gridpoint}%
    \put(143.50,125.50){\gridpoint}%
    \put(143.50,159.00){\gridpoint}%
    \Line(110.00,58.50)(110.00,31.00)\polygon*(110.00,25.00)(112.55,31.00)(107.45,31.00)%
    \Line(110.00,58.50)(137.50,58.50)\polygon*(143.50,58.50)(137.50,61.05)(137.50,55.95)%
    \Line(110.00,58.50)(78.40,153.31)\polygon*(76.50,159.00)(75.98,152.50)(80.82,154.11)%
    \put(110.00,58.50){\color{ink}\circle*{5}}%
%
    \beads{101.50}{16.25}{0}{1}%
    \beads{110.00}{16.25}{0}{1}%
    \beads{118.50}{16.25}{0}{1}%
    \beads{101.50}{7.75}{0}{1}%
    \beads{110.00}{7.75}{0}{1}%
    \beads{118.50}{7.75}{0}{1}%
%
    \beads{152.25}{58.50}{0}{2}%
%
    \beads{69.44}{167.44}{0}{1}%
    \beads{77.94}{167.44}{0}{1}}}%
  {{\polypic{56.333333333333336}{153.0}{{\color{mist!54}\polygon*(4.00,149.00)(4.00,4.00)(52.33,4.00)}{\color{guide}\put(-20.17,4.00){\circle*{1.75}}\put(-20.17,28.17){\circle*{1.75}}\put(-20.17,52.33){\circle*{1.75}}\put(-20.17,76.50){\circle*{1.75}}\put(-20.17,100.67){\circle*{1.75}}\put(-20.17,124.83){\circle*{1.75}}\put(-20.17,149.00){\circle*{1.75}}\put(28.17,100.67){\circle*{1.75}}\put(28.17,124.83){\circle*{1.75}}\put(28.17,149.00){\circle*{1.75}}\put(52.33,28.17){\circle*{1.75}}\put(52.33,52.33){\circle*{1.75}}\put(52.33,76.50){\circle*{1.75}}\put(52.33,100.67){\circle*{1.75}}\put(52.33,124.83){\circle*{1.75}}\put(52.33,149.00){\circle*{1.75}}\put(76.50,4.00){\circle*{1.75}}\put(76.50,28.17){\circle*{1.75}}\put(76.50,52.33){\circle*{1.75}}\put(76.50,76.50){\circle*{1.75}}\put(76.50,100.67){\circle*{1.75}}\put(76.50,124.83){\circle*{1.75}}\put(76.50,149.00){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,149.00)(4.00,4.00)(52.33,4.00)}{\color{ink}\put(28.17,28.17){\circle*{2.45}}\put(28.17,52.33){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,28.17){\circle*{2.65}}\put(4.00,52.33){\circle*{2.65}}\put(4.00,76.50){\circle*{2.65}}\put(4.00,100.67){\circle*{2.65}}\put(4.00,124.83){\circle*{2.65}}\put(4.00,149.00){\circle*{2.65}}\put(28.17,4.00){\circle*{2.65}}\put(28.17,76.50){\circle*{2.65}}\put(52.33,4.00){\circle*{2.65}}}{\color{weight}\put(4.00,124.83){\circle*{3.8}}\put(4.00,100.67){\circle*{3.8}}\put(4.00,76.50){\circle*{3.8}}\put(4.00,52.33){\circle*{3.8}}\put(4.00,28.17){\circle*{3.8}}\put(28.17,76.50){\circle*{3.8}}}}}{\cbezier(65.25,36.00)(65.25,43.07)(72.30,48.80)(81.00,48.80)\cbezier(81.00,48.80)(89.70,48.80)(96.75,43.07)(96.75,36.00)\cbezier(96.75,36.00)(96.75,28.93)(89.70,23.20)(81.00,23.20)\cbezier(81.00,23.20)(72.30,23.20)(65.25,28.93)(65.25,36.00)\vertex{65.25}{36.0}{2}{52.25}{36.0}{0}\vertex{88.39}{47.3}{2}{93.55}{59.24}{0}\vertex{88.27}{24.65}{2}{93.34}{12.67}{0}}}
\specimen{1-004}{3;1^{9}}{10}{1}{\positive{{D_{5}}}{5}{4}{R\simeq {D_{5}}}}{8}{4}%
  {\rays{184}{\gridline{0}{(65.33,25.00)(65.33,159.00)}%
    \gridline{1}{(110.00,25.00)(110.00,159.00)}%
    \gridline{0}{(154.67,25.00)(154.67,159.00)}%
    \gridline{0}{(65.33,25.00)(154.67,25.00)}%
    \gridline{1}{(65.33,69.67)(154.67,69.67)}%
    \gridline{0}{(65.33,114.33)(154.67,114.33)}%
    \gridline{0}{(65.33,159.00)(154.67,159.00)}%
    \put(65.33,25.00){\gridpoint}%
    \put(65.33,69.67){\gridpoint}%
    \put(65.33,114.33){\gridpoint}%
    \put(110.00,69.67){\gridpoint}%
    \put(110.00,114.33){\gridpoint}%
    \put(110.00,159.00){\gridpoint}%
    \put(154.67,25.00){\gridpoint}%
    \put(154.67,114.33){\gridpoint}%
    \put(154.67,159.00){\gridpoint}%
    \Line(110.00,69.67)(110.00,31.00)\polygon*(110.00,25.00)(112.55,31.00)(107.45,31.00)%
    \Line(110.00,69.67)(148.67,69.67)\polygon*(154.67,69.67)(148.67,72.22)(148.67,67.12)%
    \Line(110.00,69.67)(68.02,153.63)\polygon*(65.33,159.00)(65.74,152.49)(70.30,154.77)%
    \put(110.00,69.67){\color{ink}\circle*{5}}%
%
    \beads{105.75}{16.25}{0}{1}%
    \beads{114.25}{16.25}{0}{1}%
    \beads{105.75}{7.75}{0}{1}%
    \beads{114.25}{7.75}{0}{1}%
%
    \beads{163.42}{69.67}{0}{1}%
    \beads{171.92}{69.67}{0}{1}%
%
    \beads{61.08}{167.75}{0}{1}%
    \beads{69.58}{167.75}{0}{1}}}%
  {{\polypic{80.5}{153.0}{{\color{mist!54}\polygon*(4.00,149.00)(4.00,4.00)(76.50,4.00)}{\color{guide}\put(-32.25,4.00){\circle*{1.75}}\put(-32.25,40.25){\circle*{1.75}}\put(-32.25,76.50){\circle*{1.75}}\put(-32.25,112.75){\circle*{1.75}}\put(-32.25,149.00){\circle*{1.75}}\put(40.25,112.75){\circle*{1.75}}\put(40.25,149.00){\circle*{1.75}}\put(76.50,40.25){\circle*{1.75}}\put(76.50,76.50){\circle*{1.75}}\put(76.50,112.75){\circle*{1.75}}\put(76.50,149.00){\circle*{1.75}}\put(112.75,4.00){\circle*{1.75}}\put(112.75,40.25){\circle*{1.75}}\put(112.75,76.50){\circle*{1.75}}\put(112.75,112.75){\circle*{1.75}}\put(112.75,149.00){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,149.00)(4.00,4.00)(76.50,4.00)}{\color{ink}\put(40.25,40.25){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,40.25){\circle*{2.65}}\put(4.00,76.50){\circle*{2.65}}\put(4.00,112.75){\circle*{2.65}}\put(4.00,149.00){\circle*{2.65}}\put(40.25,4.00){\circle*{2.65}}\put(40.25,76.50){\circle*{2.65}}\put(76.50,4.00){\circle*{2.65}}}{\color{weight}\put(4.00,112.75){\circle*{3.8}}\put(4.00,76.50){\circle*{3.8}}\put(4.00,40.25){\circle*{3.8}}\put(40.25,4.00){\circle*{3.8}}\put(40.25,76.50){\circle*{3.8}}}}}{\cbezier(62.00,36.00)(62.00,43.95)(70.51,50.40)(81.00,50.40)\cbezier(81.00,50.40)(91.49,50.40)(100.00,43.95)(100.00,36.00)\cbezier(100.00,36.00)(100.00,28.05)(91.49,21.60)(81.00,21.60)\cbezier(81.00,21.60)(70.51,21.60)(62.00,28.05)(62.00,36.00)\vertex{62.0}{36.0}{2}{49.0}{36.0}{0}\vertex{81.0}{50.4}{2}{81.0}{63.4}{0}\vertex{100.0}{36.0}{2}{113.0}{36.0}{0}\vertex{80.83}{21.6}{2}{80.75}{8.6}{0}}}
\clearpage
\charthead{1}{1-005}{1-006}{3}{5}
\specimen{1-005}{3;1^{9}}{10}{1}{\positive{{A_{4}}}{4}{5}{R\simeq {A_{4}}}}{7}{5}%
  {\rays{184}{\gridline{0}{(65.33,25.00)(65.33,159.00)}%
    \gridline{1}{(110.00,25.00)(110.00,159.00)}%
    \gridline{0}{(154.67,25.00)(154.67,159.00)}%
    \gridline{0}{(65.33,25.00)(154.67,25.00)}%
    \gridline{1}{(65.33,69.67)(154.67,69.67)}%
    \gridline{0}{(65.33,114.33)(154.67,114.33)}%
    \gridline{0}{(65.33,159.00)(154.67,159.00)}%
    \put(65.33,25.00){\gridpoint}%
    \put(65.33,69.67){\gridpoint}%
    \put(65.33,114.33){\gridpoint}%
    \put(110.00,69.67){\gridpoint}%
    \put(110.00,114.33){\gridpoint}%
    \put(110.00,159.00){\gridpoint}%
    \put(154.67,114.33){\gridpoint}%
    \put(154.67,159.00){\gridpoint}%
    \Line(110.00,69.67)(110.00,31.00)\polygon*(110.00,25.00)(112.55,31.00)(107.45,31.00)%
    \Line(110.00,69.67)(150.42,29.24)\polygon*(154.67,25.00)(152.23,31.05)(148.62,27.44)%
    \Line(110.00,69.67)(148.67,69.67)\polygon*(154.67,69.67)(148.67,72.22)(148.67,67.12)%
    \Line(110.00,69.67)(68.02,153.63)\polygon*(65.33,159.00)(65.74,152.49)(70.30,154.77)%
    \put(110.00,69.67){\color{ink}\circle*{5}}%
%
    \beads{101.50}{16.25}{0}{1}%
    \beads{110.00}{16.25}{0}{1}%
    \beads{118.50}{16.25}{0}{1}%
%
    \beads{61.08}{167.75}{0}{1}%
    \beads{69.58}{167.75}{0}{1}%
%
    \beads{161.66}{18.01}{0}{1}%
%
    \beads{163.42}{69.67}{0}{1}}}%
  {{\polypic{80.5}{153.0}{{\color{mist!54}\polygon*(4.00,149.00)(4.00,40.25)(40.25,4.00)(76.50,4.00)}{\color{guide}\put(-32.25,4.00){\circle*{1.75}}\put(-32.25,40.25){\circle*{1.75}}\put(-32.25,76.50){\circle*{1.75}}\put(-32.25,112.75){\circle*{1.75}}\put(-32.25,149.00){\circle*{1.75}}\put(4.00,4.00){\circle*{1.75}}\put(40.25,112.75){\circle*{1.75}}\put(40.25,149.00){\circle*{1.75}}\put(76.50,40.25){\circle*{1.75}}\put(76.50,76.50){\circle*{1.75}}\put(76.50,112.75){\circle*{1.75}}\put(76.50,149.00){\circle*{1.75}}\put(112.75,4.00){\circle*{1.75}}\put(112.75,40.25){\circle*{1.75}}\put(112.75,76.50){\circle*{1.75}}\put(112.75,112.75){\circle*{1.75}}\put(112.75,149.00){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,149.00)(4.00,40.25)(40.25,4.00)(76.50,4.00)}{\color{ink}\put(40.25,40.25){\circle*{2.45}}}{\color{direction}\put(4.00,40.25){\circle*{2.65}}\put(4.00,76.50){\circle*{2.65}}\put(4.00,112.75){\circle*{2.65}}\put(4.00,149.00){\circle*{2.65}}\put(40.25,4.00){\circle*{2.65}}\put(40.25,76.50){\circle*{2.65}}\put(76.50,4.00){\circle*{2.65}}}{\color{weight}\put(4.00,112.75){\circle*{3.8}}\put(4.00,76.50){\circle*{3.8}}\put(40.25,76.50){\circle*{3.8}}}}}{\cbezier(58.75,36.00)(58.75,44.84)(68.71,52.00)(81.00,52.00)\cbezier(81.00,52.00)(93.29,52.00)(103.25,44.84)(103.25,36.00)\cbezier(103.25,36.00)(103.25,27.16)(93.29,20.00)(81.00,20.00)\cbezier(81.00,20.00)(68.71,20.00)(58.75,27.16)(58.75,36.00)\vertex{58.75}{36.0}{2}{45.75}{36.0}{0}\vertex{75.05}{51.42}{2}{72.51}{64.17}{0}\vertex{97.92}{46.39}{2}{106.29}{56.34}{0}\vertex{97.79}{25.5}{2}{106.08}{15.49}{0}\vertex{74.87}{20.62}{2}{72.24}{7.89}{0}}}
\specimen{1-006}{3;1^{9}}{10}{1}{\positive{{A_{2}}\oplus {A_{1}}}{3}{6}{R\simeq {A_{2}}\oplus {A_{1}}}}{6}{6}%
  {\rays{184}{\gridline{0}{(33.45,40.97)(33.45,143.03)}%
    \gridline{1}{(84.48,40.97)(84.48,143.03)}%
    \gridline{0}{(135.52,40.97)(135.52,143.03)}%
    \gridline{0}{(186.55,40.97)(186.55,143.03)}%
    \gridline{0}{(33.45,40.97)(186.55,40.97)}%
    \gridline{1}{(33.45,92.00)(186.55,92.00)}%
    \gridline{0}{(33.45,143.03)(186.55,143.03)}%
    \put(33.45,40.97){\gridpoint}%
    \put(33.45,92.00){\gridpoint}%
    \put(84.48,92.00){\gridpoint}%
    \put(84.48,143.03){\gridpoint}%
    \put(135.52,40.97){\gridpoint}%
    \put(135.52,92.00){\gridpoint}%
    \put(135.52,143.03){\gridpoint}%
    \put(186.55,40.97){\gridpoint}%
    \put(186.55,92.00){\gridpoint}%
    \Line(84.48,92.00)(84.48,46.97)\polygon*(84.48,40.97)(87.03,46.97)(81.93,46.97)%
    \Line(84.48,92.00)(181.18,140.35)\polygon*(186.55,143.03)(180.04,142.63)(182.32,138.07)%
    \Line(84.48,92.00)(37.69,138.79)\polygon*(33.45,143.03)(35.89,136.99)(39.50,140.59)%
    \put(84.48,92.00){\color{ink}\circle*{5}}%
%
    \beads{75.98}{32.22}{0}{1}%
    \beads{84.48}{32.22}{0}{1}%
    \beads{92.98}{32.22}{0}{1}%
%
    \beads{22.21}{150.03}{0}{1}%
    \beads{30.71}{150.03}{0}{1}%
%
    \beads{193.54}{150.02}{0}{1}}}%
  {{\polypic{104.66666666666667}{153.0}{{\color{mist!54}\polygon*(4.00,149.00)(4.00,4.00)(100.67,52.33)}{\color{guide}\put(-44.33,4.00){\circle*{1.75}}\put(-44.33,52.33){\circle*{1.75}}\put(-44.33,100.67){\circle*{1.75}}\put(-44.33,149.00){\circle*{1.75}}\put(52.33,4.00){\circle*{1.75}}\put(52.33,149.00){\circle*{1.75}}\put(100.67,4.00){\circle*{1.75}}\put(100.67,100.67){\circle*{1.75}}\put(100.67,149.00){\circle*{1.75}}\put(149.00,4.00){\circle*{1.75}}\put(149.00,52.33){\circle*{1.75}}\put(149.00,100.67){\circle*{1.75}}\put(149.00,149.00){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,149.00)(4.00,4.00)(100.67,52.33)}{\color{ink}\put(52.33,52.33){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,52.33){\circle*{2.65}}\put(4.00,100.67){\circle*{2.65}}\put(4.00,149.00){\circle*{2.65}}\put(52.33,100.67){\circle*{2.65}}\put(100.67,52.33){\circle*{2.65}}}{\color{weight}\put(4.00,100.67){\circle*{3.8}}\put(4.00,52.33){\circle*{3.8}}\put(52.33,100.67){\circle*{3.8}}}}}{\cbezier(55.50,36.00)(55.50,45.72)(66.92,53.60)(81.00,53.60)\cbezier(81.00,53.60)(95.08,53.60)(106.50,45.72)(106.50,36.00)\cbezier(106.50,36.00)(106.50,26.28)(95.08,18.40)(81.00,18.40)\cbezier(81.00,18.40)(66.92,18.40)(55.50,26.28)(55.50,36.00)\vertex{55.5}{36.0}{2}{42.5}{36.0}{0}\vertex{69.82}{51.82}{2}{65.67}{64.14}{0}\vertex{92.38}{51.75}{2}{96.61}{64.04}{0}\vertex{106.5}{36.0}{2}{119.5}{36.0}{0}\vertex{92.18}{20.18}{2}{96.33}{7.86}{0}\vertex{69.62}{20.25}{2}{65.39}{7.96}{0}}}
\clearpage
\charthead{1}{1-007}{1-008}{4}{5}
\specimen{1-007}{3;1^{9}}{10}{1}{\positive{{A_{1}}}{2}{7}{T\simeq \langle 14\rangle,\quad h=2}}{5}{7}%
  {\rays{184}{\gridline{0}{(65.33,25.00)(65.33,159.00)}%
    \gridline{1}{(110.00,25.00)(110.00,159.00)}%
    \gridline{0}{(154.67,25.00)(154.67,159.00)}%
    \gridline{0}{(65.33,25.00)(154.67,25.00)}%
    \gridline{1}{(65.33,69.67)(154.67,69.67)}%
    \gridline{0}{(65.33,114.33)(154.67,114.33)}%
    \gridline{0}{(65.33,159.00)(154.67,159.00)}%
    \put(65.33,69.67){\gridpoint}%
    \put(65.33,114.33){\gridpoint}%
    \put(110.00,69.67){\gridpoint}%
    \put(110.00,114.33){\gridpoint}%
    \put(110.00,159.00){\gridpoint}%
    \put(154.67,25.00){\gridpoint}%
    \put(154.67,114.33){\gridpoint}%
    \put(154.67,159.00){\gridpoint}%
    \Line(110.00,69.67)(69.58,29.24)\polygon*(65.33,25.00)(71.38,27.44)(67.77,31.05)%
    \Line(110.00,69.67)(110.00,31.00)\polygon*(110.00,25.00)(112.55,31.00)(107.45,31.00)%
    \Line(110.00,69.67)(148.67,69.67)\polygon*(154.67,69.67)(148.67,72.22)(148.67,67.12)%
    \Line(110.00,69.67)(68.02,153.63)\polygon*(65.33,159.00)(65.74,152.49)(70.30,154.77)%
    \put(110.00,69.67){\color{ink}\circle*{5}}%
%
    \beads{163.42}{69.67}{0}{1}%
    \beads{171.92}{69.67}{0}{1}%
%
    \beads{58.34}{18.01}{0}{1}%
%
    \beads{110.00}{16.25}{0}{1}%
%
    \beads{58.34}{165.99}{0}{1}}}%
  {{\polypic{138.10764773832474}{138.10764773832474}{{\color{mist!54}\polygon*(69.05,134.11)(4.00,69.05)(4.00,4.00)(134.11,4.00)}{\color{guide}\put(4.00,134.11){\circle*{1.75}}\put(134.11,69.05){\circle*{1.75}}\put(134.11,134.11){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(69.05,134.11)(4.00,69.05)(4.00,4.00)(134.11,4.00)}{\color{ink}\put(69.05,69.05){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,69.05){\circle*{2.65}}\put(69.05,4.00){\circle*{2.65}}\put(69.05,134.11){\circle*{2.65}}\put(134.11,4.00){\circle*{2.65}}}{\color{weight}\put(69.05,4.00){\circle*{3.8}}}}}{\cbezier(52.25,36.00)(52.25,46.49)(65.12,55.00)(81.00,55.00)\cbezier(81.00,55.00)(96.88,55.00)(109.75,46.49)(109.75,36.00)\cbezier(109.75,36.00)(109.75,25.51)(96.88,17.00)(81.00,17.00)\cbezier(81.00,17.00)(65.12,17.00)(52.25,25.51)(52.25,36.00)\vertex{52.25}{36.0}{2}{39.25}{36.0}{0}\vertex{65.34}{51.93}{2}{60.21}{63.88}{0}\vertex{86.49}{54.65}{2}{88.14}{67.54}{0}\vertex{105.77}{45.64}{2}{115.48}{54.29}{0}\vertex{105.64}{26.21}{2}{115.26}{17.47}{0}\vertex{86.24}{17.32}{2}{87.82}{4.41}{0}\vertex{65.13}{20.16}{2}{59.92}{8.25}{0}}}
\specimen{1-008}{3;1^{9}}{10}{1}{\positive{\varnothing}{1}{8}{R\simeq \langle 8\rangle}}{4}{8}%
  {\rays{184}{\gridline{0}{(44.95,26.95)(44.95,157.05)}%
    \gridline{1}{(88.32,26.95)(88.32,157.05)}%
    \gridline{0}{(131.68,26.95)(131.68,157.05)}%
    \gridline{0}{(175.05,26.95)(175.05,157.05)}%
    \gridline{0}{(44.95,26.95)(175.05,26.95)}%
    \gridline{1}{(44.95,70.32)(175.05,70.32)}%
    \gridline{0}{(44.95,113.68)(175.05,113.68)}%
    \gridline{0}{(44.95,157.05)(175.05,157.05)}%
    \put(44.95,26.95){\gridpoint}%
    \put(44.95,113.68){\gridpoint}%
    \put(88.32,70.32){\gridpoint}%
    \put(88.32,113.68){\gridpoint}%
    \put(88.32,157.05){\gridpoint}%
    \put(131.68,26.95){\gridpoint}%
    \put(131.68,70.32){\gridpoint}%
    \put(131.68,113.68){\gridpoint}%
    \put(131.68,157.05){\gridpoint}%
    \put(175.05,70.32){\gridpoint}%
    \put(175.05,113.68){\gridpoint}%
    \put(175.05,157.05){\gridpoint}%
    \Line(88.32,70.32)(88.32,32.95)\polygon*(88.32,26.95)(90.87,32.95)(85.77,32.95)%
    \Line(88.32,70.32)(169.69,29.63)\polygon*(175.05,26.95)(170.83,31.91)(168.55,27.35)%
    \Line(88.32,70.32)(47.63,151.69)\polygon*(44.95,157.05)(45.35,150.55)(49.91,152.83)%
    \Line(88.32,70.32)(50.95,70.32)\polygon*(44.95,70.32)(50.95,67.77)(50.95,72.87)%
    \put(88.32,70.32){\color{ink}\circle*{5}}%
%
    \beads{88.32}{18.20}{0}{1}%
%
    \beads{182.05}{19.95}{0}{1}%
%
    \beads{37.95}{164.05}{0}{1}%
%
    \beads{36.20}{70.32}{0}{1}}}%
  {{\polypic{138.10764773832474}{138.10764773832474}{{\color{mist!54}\polygon*(4.00,134.11)(4.00,69.05)(134.11,4.00)(69.05,134.11)}{\color{guide}\put(4.00,4.00){\circle*{1.75}}\put(69.05,4.00){\circle*{1.75}}\put(134.11,69.05){\circle*{1.75}}\put(134.11,134.11){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,134.11)(4.00,69.05)(134.11,4.00)(69.05,134.11)}{\color{ink}\put(69.05,69.05){\circle*{2.45}}}{\color{direction}\put(4.00,69.05){\circle*{2.65}}\put(4.00,134.11){\circle*{2.65}}\put(69.05,134.11){\circle*{2.65}}\put(134.11,4.00){\circle*{2.65}}}{\color{weight}}}}{\cbezier(49.00,36.00)(49.00,46.49)(63.33,55.00)(81.00,55.00)\cbezier(81.00,55.00)(98.67,55.00)(113.00,46.49)(113.00,36.00)\cbezier(113.00,36.00)(113.00,25.51)(98.67,17.00)(81.00,17.00)\cbezier(81.00,17.00)(63.33,17.00)(49.00,25.51)(49.00,36.00)\vertex{49.0}{36.0}{2}{36.0}{36.0}{0}\vertex{61.3}{50.97}{2}{55.83}{62.77}{0}\vertex{81.28}{55.0}{2}{81.35}{68.0}{0}\vertex{100.92}{50.87}{2}{106.47}{62.62}{0}\vertex{113.0}{35.83}{2}{126.0}{35.64}{0}\vertex{100.7}{21.03}{2}{106.17}{9.23}{0}\vertex{80.72}{17.0}{2}{80.65}{4.0}{0}\vertex{61.08}{21.13}{2}{55.53}{9.38}{0}}}
\clearpage
\charthead{1}{1-009}{1-010}{5}{5}
\specimen{1-009}{3;1^{9}}{10}{2}{\positive{{A_{1}}}{1}{2}{R\simeq {A_{1}}}}{4}{8}%
  {\rays{184}{\gridline{0}{(27.71,50.86)(27.71,133.14)}%
    \gridline{0}{(68.86,50.86)(68.86,133.14)}%
    \gridline{1}{(110.00,50.86)(110.00,133.14)}%
    \gridline{0}{(151.14,50.86)(151.14,133.14)}%
    \gridline{0}{(192.29,50.86)(192.29,133.14)}%
    \gridline{0}{(27.71,50.86)(192.29,50.86)}%
    \gridline{1}{(27.71,92.00)(192.29,92.00)}%
    \gridline{0}{(27.71,133.14)(192.29,133.14)}%
    \put(27.71,50.86){\gridpoint}%
    \put(27.71,92.00){\gridpoint}%
    \put(68.86,50.86){\gridpoint}%
    \put(68.86,92.00){\gridpoint}%
    \put(68.86,133.14){\gridpoint}%
    \put(110.00,92.00){\gridpoint}%
    \put(110.00,133.14){\gridpoint}%
    \put(151.14,50.86){\gridpoint}%
    \put(151.14,92.00){\gridpoint}%
    \put(151.14,133.14){\gridpoint}%
    \put(192.29,50.86){\gridpoint}%
    \put(192.29,92.00){\gridpoint}%
    \Line(110.00,92.00)(110.00,56.86)\polygon*(110.00,50.86)(112.55,56.86)(107.45,56.86)%
    \Line(110.00,92.00)(186.92,130.46)\polygon*(192.29,133.14)(185.78,132.74)(188.06,128.18)%
    \Line(110.00,92.00)(33.08,130.46)\polygon*(27.71,133.14)(31.94,128.18)(34.22,132.74)%
    \put(110.00,92.00){\color{ink}\circle*{5}}%
%
    \beads{105.75}{42.11}{0}{1}%
    \beads{114.25}{42.11}{0}{1}%
%
    \beads{199.28}{140.14}{0}{1}%
%
    \beads{20.72}{140.14}{0}{1}}}%
  {{\polypic{138.10764773832474}{138.10764773832474}{{\color{mist!54}\polygon*(4.00,134.11)(4.00,4.00)(134.11,69.05)}{\color{guide}\put(69.05,4.00){\circle*{1.75}}\put(69.05,134.11){\circle*{1.75}}\put(134.11,4.00){\circle*{1.75}}\put(134.11,134.11){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,134.11)(4.00,4.00)(134.11,69.05)}{\color{ink}\put(69.05,69.05){\circle*{2.45}}}{\color{direction}\put(4.00,4.00){\circle*{2.65}}\put(4.00,69.05){\circle*{2.65}}\put(4.00,134.11){\circle*{2.65}}\put(134.11,69.05){\circle*{2.65}}}{\color{weight}\put(4.00,69.05){\circle*{3.8}}}}}{\cbezier(49.00,36.00)(49.00,46.49)(63.33,55.00)(81.00,55.00)\cbezier(81.00,55.00)(98.67,55.00)(113.00,46.49)(113.00,36.00)\cbezier(113.00,36.00)(113.00,25.51)(98.67,17.00)(81.00,17.00)\cbezier(81.00,17.00)(63.33,17.00)(49.00,25.51)(49.00,36.00)\vertex{49.0}{36.0}{2}{36.0}{36.0}{0}\vertex{61.3}{50.97}{2}{55.83}{62.77}{0}\vertex{81.28}{55.0}{2}{81.35}{68.0}{0}\vertex{100.92}{50.87}{2}{106.47}{62.62}{0}\vertex{113.0}{35.83}{2}{126.0}{35.64}{0}\vertex{100.7}{21.03}{2}{106.17}{9.23}{0}\vertex{80.72}{17.0}{2}{80.65}{4.0}{0}\vertex{61.08}{21.13}{2}{55.53}{9.38}{0}}}
\specimen{1-010}{3;1^{9}}{10}{3}{\positive{\varnothing}{0}{1}{R\simeq 0}}{3}{9}%
  {\rays{184}{\gridline{0}{(27.71,50.86)(27.71,133.14)}%
    \gridline{0}{(55.14,50.86)(55.14,133.14)}%
    \gridline{0}{(82.57,50.86)(82.57,133.14)}%
    \gridline{1}{(110.00,50.86)(110.00,133.14)}%
    \gridline{0}{(137.43,50.86)(137.43,133.14)}%
    \gridline{0}{(164.86,50.86)(164.86,133.14)}%
    \gridline{0}{(192.29,50.86)(192.29,133.14)}%
    \gridline{0}{(27.71,50.86)(192.29,50.86)}%
    \gridline{1}{(27.71,78.29)(192.29,78.29)}%
    \gridline{0}{(27.71,105.71)(192.29,105.71)}%
    \gridline{0}{(27.71,133.14)(192.29,133.14)}%
    \put(27.71,50.86){\gridpoint}%
    \put(27.71,78.29){\gridpoint}%
    \put(27.71,105.71){\gridpoint}%
    \put(55.14,50.86){\gridpoint}%
    \put(55.14,78.29){\gridpoint}%
    \put(55.14,105.71){\gridpoint}%
    \put(55.14,133.14){\gridpoint}%
    \put(82.57,50.86){\gridpoint}%
    \put(82.57,78.29){\gridpoint}%
    \put(82.57,105.71){\gridpoint}%
    \put(82.57,133.14){\gridpoint}%
    \put(110.00,78.29){\gridpoint}%
    \put(110.00,105.71){\gridpoint}%
    \put(110.00,133.14){\gridpoint}%
    \put(137.43,50.86){\gridpoint}%
    \put(137.43,78.29){\gridpoint}%
    \put(137.43,105.71){\gridpoint}%
    \put(137.43,133.14){\gridpoint}%
    \put(164.86,50.86){\gridpoint}%
    \put(164.86,78.29){\gridpoint}%
    \put(164.86,105.71){\gridpoint}%
    \put(164.86,133.14){\gridpoint}%
    \put(192.29,78.29){\gridpoint}%
    \put(192.29,105.71){\gridpoint}%
    \put(192.29,133.14){\gridpoint}%
    \Line(110.00,78.29)(110.00,56.86)\polygon*(110.00,50.86)(112.55,56.86)(107.45,56.86)%
    \Line(110.00,78.29)(186.60,52.75)\polygon*(192.29,50.86)(187.40,55.17)(185.79,50.33)%
    \Line(110.00,78.29)(32.71,129.82)\polygon*(27.71,133.14)(31.29,127.69)(34.12,131.94)%
    \put(110.00,78.29){\color{ink}\circle*{5}}%
%
    \beads{110.00}{42.11}{0}{1}%
%
    \beads{200.73}{48.04}{0}{1}%
%
    \beads{20.72}{140.14}{0}{1}}}%
  {{\polypic{161.09725415816325}{110.06483610544217}{{\color{mist!54}\polygon*(4.00,106.06)(4.00,55.03)(157.10,4.00)}{\color{guide}\put(4.00,4.00){\circle*{1.75}}\put(55.03,4.00){\circle*{1.75}}\put(55.03,106.06){\circle*{1.75}}\put(106.06,4.00){\circle*{1.75}}\put(106.06,55.03){\circle*{1.75}}\put(106.06,106.06){\circle*{1.75}}\put(157.10,55.03){\circle*{1.75}}\put(157.10,106.06){\circle*{1.75}}}{\color{direction}\linethickness{1.15pt}\polygon(4.00,106.06)(4.00,55.03)(157.10,4.00)}{\color{ink}\put(55.03,55.03){\circle*{2.45}}}{\color{direction}\put(4.00,55.03){\circle*{2.65}}\put(4.00,106.06){\circle*{2.65}}\put(157.10,4.00){\circle*{2.65}}}{\color{weight}}}}{\cbezier(45.75,36.00)(45.75,46.49)(61.53,55.00)(81.00,55.00)\cbezier(81.00,55.00)(100.47,55.00)(116.25,46.49)(116.25,36.00)\cbezier(116.25,36.00)(116.25,25.51)(100.47,17.00)(81.00,17.00)\cbezier(81.00,17.00)(61.53,17.00)(45.75,25.51)(45.75,36.00)\vertex{45.75}{36.0}{2}{32.75}{36.0}{0}\vertex{57.64}{50.23}{2}{52.05}{61.96}{0}\vertex{76.4}{54.84}{2}{75.48}{67.8}{0}\vertex{95.62}{53.29}{2}{98.72}{65.91}{0}\vertex{112.41}{44.63}{2}{121.86}{53.56}{0}\vertex{112.27}{27.23}{2}{121.62}{18.2}{0}\vertex{95.34}{18.64}{2}{98.37}{6.0}{0}\vertex{76.09}{17.18}{2}{75.11}{4.22}{0}\vertex{57.41}{21.88}{2}{51.74}{10.18}{0}}}
\clearpage

\input{fans2}
\input{fans3}
\input{fans4}
\input{fans5-1}
\input{fans5-2}

\endgroup
\fi
\end{document}